\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{xcolor,booktabs,microtype,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182F44}
\definecolor{teal}{HTML}{00676A}
\definecolor{slate}{HTML}{485F73}
\definecolor{pale}{HTML}{EAF4F3}
\definecolor{rust}{HTML}{934123}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdfauthor={Mark Stander},
pdftitle={A horizon-free spacetime with an eternally invisible scalar wave},
pdfsubject={Scalar waves, all-time observation and geometry}}
\renewcommand{\sectionmark}[1]{}
\newcommand{\running}[1]{\markboth{#1}{}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\chap}[2]{\section{#2}\running{#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 2pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{prop}{Proposition}
\newtheorem{lem}[prop]{Lemma}
\newtheorem{thm}[prop]{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\op}{\operatorname{op}}
\newcommand{\ET}{\mathcal E^{T}}
\newcommand{\test}{C_c^\infty}
\DeclareMathOperator{\erf}{erf}
\allowdisplaybreaks[1]
\newcommand{\A}{\mathcal A}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathbb T}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\rd}{\mathrm{rd}}
\newcommand{\HHd}{\mathcal H_{\rm rest}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\subhead}[1]{\par\medskip\noindent{\color{teal}\sffamily\bfseries #1}\par\nobreak\smallskip}

\title{A horizon-free spacetime with\\an eternally invisible scalar wave}
\author{Mark Stander}
\date{4 January 2027}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
  {\LARGE\bfseries\color{ink}\@title\par}
  \medskip
  {\large\@author\par}
  \smallskip
  {\small\href{mailto:mark.stander@gmail.com}{\texttt{mark.stander@gmail.com}}%
  \enspace\textperiodcentered\enspace\@date\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
A laboratory can be in two-way causal contact with every event and still fail to determine a free field from its entire measurement history. We construct a smooth periodic spacetime on \(\R^{1+3}\), exactly flat outside a ball, with a nonzero real Klein--Gordon wave confined inside it forever. The entire exterior misses a perfectly distinguishable bit in pure Hadamard states. For each fixed mass the spatial metric can be uniformly close to Euclidean at fixed outer radius. A strict convexity argument rules out this exterior obstruction for Minkowski light cones and for sufficiently small first derivatives near flat space. We give a lower bound on the classical cost of a detectable signal and exhibit a complete ray with negative averaged null energy in a specified matching region.

In a separate extension two independent real solutions give a hidden quantum oscillator. On a closed spatial three-sphere the construction can approach the Einstein static metric smoothly, with strict dominant energy. We give an engineered classical Einstein--matter model for two opposite waves in this second geometry and propose matching logarithmic energy bounds for a normalised pair near the round limit. We also treat expansion, separating an eternal model from examples with finite conformal duration and cosmological horizons.

\end{abstract}

\chap{The question}{What can an observer learn in unlimited time?}\label{sec:start}
Put a laboratory in a flat exterior region. Give it the joint statistics of \emph{every} field measurement it could make there, for as long as it likes. A traveller can depart from the laboratory, visit any chosen event and return. Must the exterior statistics determine the outcome probabilities for the traveller's measurement?

For some smooth geometries the answer is no. Even expanding the laboratory to the entire exterior and allowing all correlations between different times leaves an ambiguity. The two preparations use one known geometry and obey the same deterministic field equation. The traveller can bring back the answer. That record uses an operation outside the specified algebra.

We use signature \(+---\), \(c=\hbar=1\), \(\Box_g=\nabla^a\nabla_a\) and minimal coupling. The timelike envelope \(\ET(O)\) contains all points on timelike segments obtained by continuously deforming a segment in \(O\) through timelike curves with both endpoints fixed \cite{SW}. Analyticity hypotheses in positive tube theorems matter \cite{St,SW}. Our examples have time dependence continuing into both the past and the future.

\topic{A distinction from a finite experiment}
For a finite tube a wave only has to stay outside the laboratory while the experiment runs. Here a wave must remain in a bounded spatial set at \emph{every} time, with no reflecting wall. This stronger requirement changes which background geometries are possible.
\clearpage
\subsection{The main assertion}
For a spacetime region \(Y\) write \(\A_\varrho(Y)\) for the von Neumann algebra generated by Weyl operators with real tests in \(Y\), in a nonzero unital representation \(\varrho\). The field algebra and the regularity needed for states are specified in Section~\ref{sec:quantum}.

\begin{thm}[All-time obstruction]\label{main}
Fix a mass \(\mu\ge0\). There exist a smooth \(2\pi\)-periodic spatial metric \(h_t\) on \(\R^3\), a closed ball \(K\), and a nonzero smooth real \(2\pi\)-periodic wave \(u\) such that
\[
 g=\dd t^2-h_t,\qquad h_t=\delta\ \text{off }K,\qquad
 (\Box_g+\mu^2)u=0,\qquad \supp u\subset\R\times\operatorname{int}K.
\]
The support stays a positive spatial distance from the boundary. The metric is uniformly equivalent on slices to the Euclidean metric. Each slice is Cauchy. The classical slice energy of the mode is constant.

For any nonempty open ball \(U\) in the exterior, put \(O=\R\times U\), \(X=\R\times(\R^3\setminus K)\) and \(M=\R^{1+3}\). Then
\[
 \ET(O)=M,\qquad \A_\varrho(O)\subseteq\A_\varrho(X)
 \subsetneq\A_\varrho(M).
\]
In a pure quasifree Hadamard representation there are two pure Hadamard states agreeing on \(X\) but perfectly distinguishable in a prescribed open region where \(u\) is nonzero somewhere. The preparations can depend on that region.
\end{thm}

\noindent
The metric may depend on the mass. Taking \(\mu=0\) gives the metric wave equation without a potential. The proof of Theorem~\ref{main} is complete by the end of Section~\ref{sec:quantum}.
\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\fill[pale] (-2.32,-1.23) rectangle (-.78,1.23);
\fill[pale] (.78,-1.23) rectangle (2.32,1.23);
\fill[teal!55] (-.78,-1.23) rectangle (.78,1.23);
\draw[slate,->] (-4.65,-1.23)--(-4.65,1.50) node[above]{\(t\)};
\draw[slate,dashed] (-3.15,-1.26)--(-3.15,1.23) (3.15,-1.26)--(3.15,1.23);
\draw[teal,thick] (-2.32,-1.23)--(-2.32,1.23) (2.32,-1.23)--(2.32,1.23);
\draw[ink,thick] (4.72,-1.26)--(4.72,1.30) node[above]{Laboratory};
\draw[rust,thick] (4.72,-1.12) ..controls (3.12,-.87) and (-.06,-.53)..(-.06,0) ..controls (-.06,.53) and (3.12,.87)..(4.72,1.12);
\fill[rust] (-.06,0) circle(2pt);
\node at (3.95,.05) {\(X\)};
\node at (-3.84,.05) {\(X\)};
\node[teal] at (-1.55,-1.5) {Collar};
\node at (0,-1.5) {Bridge};
\node[teal] at (1.55,-1.5) {Collar};
\node[slate] at (-3.15,-1.5) {\(\partial K\)};
\node[slate] at (3.15,-1.5) {\(\partial K\)};
\end{tikzpicture}
\caption{Schematic of a crossing. The two ends of the wave lie in the interior. The time axis can be stretched to allow a timelike round trip. The spatial block is a toroidal shell, so the drawing suppresses its angular coordinates and the rest of the surrounding ball.}\label{fig:overview}
\end{figure}

\topic{Construction}
The crossing and cutoff strategy follows the annular waves of Liao, L\"u, Zhang and Zheng \cite{Liao}. The estimates below are included in full. We change the spatial flux where a cutoff creates error, use a third direction to keep the volume density fixed, then close the solution by reflection. No exterior continuation from the cited construction is needed.
 The two-wave extension in Section~\ref{sec:pair} has separate proofs and is unnecessary for Theorem~\ref{main}.

\clearpage
\chap{The two modes}{An annulus with a controlled amplitude ratio}\label{sec:ann}
Use product coordinates \(r,\theta,z\), with both angles of period \(2\pi\). For now all modes are independent of \(z\). Write
\[
 L=\partial_t^2-r^{-1}\partial_r(r\partial_r)-r^{-2}\partial_\theta^2+\mu^2 .
\]
For \(j\) sufficiently large define
\[
 h_j=(9/10)^j,\quad r_j=1+h_j,\quad I_j=[r_{j+1},r_j],
\]
\[
 \lambda_j=\lceil(5/4)^j\rceil,\quad \kappa_j=(\lambda_j^2-\mu^2)^{1/2},
 \qquad m_j=\lceil\kappa_j(1+1.12h_j)\rceil .
\]
The scalar numbers \(h_j\) here measure radii. They are distinct from the spatial metric \(h_t\). In the massless case \(\kappa_j=\lambda_j\). With positive constants \(c_j\) set
\[
 A_j=c_jJ_{m_j}(\kappa_jr),\qquad \psi_j=\lambda_jt+m_j\theta,\qquad
 f_j=A_j\cos\psi_j .
\]
Bessel's equation gives \(L f_j=0\). Only \(I_j\) and \(I_{j-1}\) matter for mode \(j\).

\topic{A barrier with a checkable starting condition}
Put \(P=rA'/A\), \(D=(m^2-\kappa^2 r^2)^{1/2}\). For \(i=j,j+1\) and \(r\in I_j\), eventually
\begin{equation}\label{barrier}
 D_i<P_i<aD_i,\qquad a=1.03 .
\end{equation}
Indeed \(rP'=D^2-P^2\) and \(P=m-\kappa^2r^2/(2m+2)+O(r^4)\) at zero. This starts above \(D\) and below \(aD\). At first lower contact \(P'=0>D'\). At first upper contact one would have
\[
 r(P-aD)'=-(a^2-1)D^2+a\kappa^2r^2/D<0
 \quad\text{if}\quad D^3/(\kappa^2 r^2)>a/(a^2-1).
\]
The ratio decreases with \(r\). Up to \(r_j\) we have \(m_i/\kappa_i\ge1+1.008h_j\), hence \(D_i^2\ge .016\,\kappa_i^2h_j\). It suffices that
\[
 \frac{(.016)^{3/2}\kappa_jh_j^{3/2}}{(1+h_j)^2}>\frac a{a^2-1}.
\]
This holds eventually since \((5/4)(9/10)^{3/2}>1\). Boundedness of \(P\) on compact subintervals away from zero precludes a first amplitude zero. The positive branch is increasing.

\topic{Separation of slopes}
For \(s=(r-1)/h_j\in[.9,1]\), factor both differences of squares. Uniformly,
\[
 \frac{D_{j+1}^2}{D_j^2}
 =\frac{25}{16}\frac{1.008-s}{1.12-s}+o(1)
 \le\frac{25}{16}\frac{.108}{.22}+o(1)<.8.
\]
Rounding costs \(O((\kappa_jh_j)^{-1})\) in the scaled turning radius. The displayed fraction decreases with \(s\). Since \(a\sqrt{.8}<1\),
\[
 (\log(A_j/A_{j+1}))'\ge c\kappa_j\sqrt{h_j},\qquad
 A_i'/A_i\ge c\kappa_j\sqrt{h_j}\quad (i=j,j+1).
\]
For each fixed \(N\), \(A_i^{(N)}/A_i\) is bounded by a polynomial in \(\lambda_j\) by the radial equation and induction. The same holds for logarithmic derivatives of either amplitude.

\clearpage
\topic{Why the starting index matters}
For \(\mu=0\), \(j\ge150\) suffices for the two barrier and slope comparisons. The lower bound in the previous test then exceeds 35. With \(l=(5/4)^j\), the squared ratio is bounded by
\[
 (1.25+l^{-1})^2\,\frac{.108+1/(lh_j)}{.22}<.768 .
\]
Here the ratio of the two sum factors is at most one because the rounded turning radii are ordered. These sufficient tests improve thereafter. At \(j=20\), by contrast, the \(j+1\) mode at \(r_j\) has \(1.881<P/D<1.882\). To reproduce this use \(m=123,\ x=109(1+.9^{20})\) and the recurrence \(R_i=x/(2(m+i)-xR_{i+1})\) for \(R_i=J_{m+i}(x)/J_{m+i-1}(x)\). Start \(R_{49}\) at 0 and 1, descend to \(R_1\) and bound \(P=m-xR_1\). The lower barrier alone gives \(0<R_{49}<1\). The recursion is increasing on this interval. We will take the starting index larger still as needed for positivity of the corrected metric.

\topic{Crossings and flatness}
Take \(J_0\) large and use all \(j\ge J_0\). Set \(A_{J_0}(r_{J_0})=1\) and match \(A_{j+1}=A_j\) at the midpoint \(b_j\) of each \(I_j\). Write \(\Lambda_j=\kappa_j h_j^{3/2}\). On the inner and outer quarters respectively,
\begin{equation}\label{ratio}
 A_j/A_{j+1}\le\e^{-c\Lambda_j},\qquad
 A_{j+1}/A_j\le\e^{-c\Lambda_j}.
\end{equation}
These follow by integrating over at least \(h_j/40\). Also
\[
 A_{j+1}(r_{j+1})\le A_{j+1}(b_j)=A_j(b_j)\le A_j(r_j)\e^{-c\Lambda_j}.
\]
Both amplitudes on \(I_j\) are at most \(A_j(r_j)\) by monotonicity and the outer comparison. Bounded ratios of successive \(\Lambda_j\) thus give \(C\e^{-c'\Lambda_j}\) for \(j>J_0\). Each exponential beats every power of \(\lambda_j\) and \(h_j^{-1}\) since \(\Lambda_j\) grows geometrically.

\topic{The cutoff}
Let \(\chi\) rise smoothly from zero to one between \(1/16\) and \(3/16\), constant before and after. On \(I_j\) put \(w=(r-r_{j+1})/(r_j-r_{j+1})\) and
\[
 v=\chi(w)f_j+\chi(1-w)f_{j+1}.
\]
The two adjacent formulas are the same pure mode near a common endpoint. Every derivative extends by zero at \(r=1\) since derivatives of the steps cost only powers of \(h_j^{-1}\). In the middle half, where cancellation is possible, \(Lv=0\). There is no division there.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=11cm,y=1cm,font=\small]
\fill[pale] (0,0) rectangle (.25,1.43) (.75,0) rectangle (1,1.43);
\fill[teal!25] (.0625,0) rectangle (.1875,1.43) (.8125,0) rectangle (.9375,1.43);
\draw[slate] (0,0)--(1,0);
\draw[slate,dashed] (.5,0)--(.5,1.5);
\draw[thick,rust] (0,.12)--(1,1.33);
\draw[thick,teal] (0,.48)--(1,.97);
\node[teal] at (.325,1.19){\(\log A_{j+1}\)};
\node[rust] at (.69,.38){\(\log A_j\)};
\foreach \x/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}
 \draw[slate] (\x,0)--(\x,-.06) node[below]{\(\lab\)};
\node at (1.058,-.19){\(w\)};
\end{tikzpicture}
\caption{Schematic logarithmic amplitudes. The darker strips show where the weaker mode is switched. Only the two narrow strips require division by a gradient.}
\end{figure}

\clearpage
\chap{The flux correction}{Changing the metric without introducing a potential}\label{sec:flux}
In either quarter let \(d\) denote the dominant mode and \(w\) the weak mode, now using \(w\) as an index. Then \(v=f_d+\zeta f_w\), with \(\zeta\) the relevant radial cutoff. In the coordinate pair \(r,\theta\) use the ordinary column gradient and coordinate divergence. Set
\[
 E=-2\zeta' A_w'-(\zeta''+r^{-1}\zeta')A_w,\qquad
 J=\binom{0}{r E\sin\psi_w/m_w}.
\]
Thus \(Lv=E\cos\psi_w\) and \(\Div J=rLv\). The mass term commutes with the cutoff.

\begin{lem}[Symmetric flux]\label{flux}
For a sufficiently late start there is a smooth positive symmetric matrix \(B\), periodic in time and angle, such that
\begin{equation}\label{fluxeq}
 v_{tt}+\mu^2v-r^{-1}\Div(rB\nabla v)=0 .
\end{equation}
It equals \(B_0=\diag(1,r^{-2})\) away from the transition strips and \(B-B_0\) is flat at \(r=1\).
\end{lem}
\begin{proof}
Put \(p=\nabla v/A_d,\ q=J/A_d\). The dominant contribution is
\[
 p_d=\binom{(A_d'/A_d)\cos\psi_d}{-m_d\sin\psi_d},\qquad
 |p_d|\ge c\kappa_j\sqrt{h_j}.
\]
At a cosine zero the angular derivative is large. For each fixed derivative order, \(p-p_d\) and \(q\) are bounded by a polynomial in \(\lambda_j\) times \(\e^{-c\Lambda_j}\) by \eqref{ratio}. Hence \(|p|\ge c'\kappa_j\sqrt{h_j}\). Use the coordinate dot product to put
\begin{equation}\label{S}
 S=\frac{qp^T+pq^T}{|p|^2}-\frac{(p\cdot q)pp^T}{|p|^4},
 \qquad B=B_0+r^{-1}S.
\end{equation}
Then \(S^T=S\), \(Sp=q\) and \(r(B-B_0)\nabla v=J\). Taking the divergence proves \eqref{fluxeq} with all coefficient derivatives included. Each fixed derivative of \(S\) has the same exponential factor with a polynomial loss. It vanishes near the quarter endpoints. Extend it by zero elsewhere. The derivative estimates imply flatness at \(1\), and increasing the starting index makes the perturbation uniformly small compared with the lower eigenvalue of \(B_0\).
\end{proof}

\topic{The time derivative of the volume}
Let \(D_0>0\) be a constant length for the second circle. On the product region take
\begin{equation}\label{det}
 h=(B^{-1})_{ij}\dd x^i\dd x^j+D_0^2 r^2\det(B)\,\dd z^2,\qquad
 (x^1,x^2)=(r,\theta).
\end{equation}
Then \(\sqrt{\det h}=D_0 r\). In particular \(\partial_t\log\sqrt{\det h}=0\). For \(z\)-independent fields the full spacetime operator is exactly \eqref{fluxeq}. With \(B=B_0\) the spatial metric is \(\dd r^2+r^2\dd\theta^2+D_0^2\dd z^2\). Holding the third coefficient fixed throughout the correction would generally spoil the equation.

\clearpage
\chap{Closing the block}{Closing the block in ordinary space}\label{sec:close}
\topic{The static bridge}
Choose \(r_0=r_{J_0}\) and extend the outer pure mode through an open interval around it. There the spatial metric is the product just described. Replace \(r\) in the angular length by a smooth positive \(b(r)\), equal to \(r\) near \(r_0\) and constant \(b_*>m_{J_0}/\kappa_{J_0}\) after a finite transition. Continue the radial function by
\[
 h=\dd r^2+b(r)^2\dd\theta^2+D_0^2\dd z^2,\qquad
 A''+(b'/b)A'+(\kappa_{J_0}^2-m_{J_0}^2/b^2)A=0.
\]
The Cauchy data at \(r_0\) give exact agreement on the overlap. In the constant region there is a nontrivial sinusoid of frequency \(\sqrt{\kappa_{J_0}^2-m_{J_0}^2/b_*^2}\). Choose an interior extremum \(r_*\). Now both the metric and \(A\) are even about \(r_*\) on an open interval. Reflect the whole first half by the pullback \(r\mapsto2r_*-r\), including the sign changes of mixed radial coefficients. This gives another solution by covariance. No join produces a surface term.

The wave is flat at \(1\) and \(r_e=2r_*-1\). Extend it by zero into narrow buffers. Extend the unperturbed product there with angular lengths \(r\) and \(2r_*-r\), respectively. Smoothness at the two ends follows from the flat correction, even though no final transition strip is closest to the end.

\topic{An explicit embedding}
Choose \(D_0\) larger than the largest extended \(r\). Embed the bounded block \(\T^2\times I\) in ordinary \(\R^3\) by
\begin{equation}\label{torus}
 ((D_0+r\cos\theta)\cos z,\ (D_0+r\cos\theta)\sin z,\ r\sin\theta).
\end{equation}
Here \(0<r<D_0\). In these coordinates the Euclidean metric has angular lengths \(r,D_0+r\cos\theta\). In each buffer first match the \(\theta\) length to \(r\), then the \(z\) length to \(D_0+r\cos\theta\), by smooth convex interpolation of the positive lengths. Leave open overlaps. Extend by \(\delta\) and the zero wave, and enclose the block strictly inside \(K\). The changes occur only where the wave is identically zero. The angles describe embedded circles, with no quotient of the ambient space.

\topic{Causality}
Compactness and periodicity give \(c\delta\le h_t\le C\delta\). A causal curve parametrised by \(t\) has Euclidean speed at most \(c^{-1/2}\). A finite limiting time would give a spatial limit and an extension. Thus each inextendible causal curve meets each time slice once. At \(x_0\in U\) the observer \((t,x_0)\) is complete and inertial. For any event \((t_0,x)\) choose a compactly supported smooth bump \(\eta(t_0)=1\) so broad that \(\|\eta'\|_\infty |x-x_0|<C^{-1/2}\). The curves
\[
 (t,x_0+s\eta(t)(x-x_0)),\qquad 0\le s\le1,
\]
restricted between times beyond the support, prove \(\ET(O)=M\).

\topic{A stronger energy check}
Define the classical energy by
\begin{equation}\label{energy}
 {\cal E}_t(u)=\tfrac12\int \big(u_t^2+|\nabla u|_{h_t}^2+\mu^2 u^2\big)\,\dd\vol_{h_t}.
\end{equation}
It is finite and periodic. For this particular solution it is constant. Indeed distinct adjacent angular integers make all cross terms in the unperturbed integrals vanish on integration over \(\theta\), and each single squared sine or cosine has constant integral. The extra gradient term, apart from \(D_0\), is \(J\cdot\nabla v\) by \eqref{S}. Its pairing with the dominant angular derivative integrates to zero, and its weak pairing is proportional to \(\sin^2\psi_w\). The reflected half gives the same answer and the bridge has one angular integer. There is no general energy conservation assertion for arbitrary waves in this metric.

\topic{A trapped light ray}
On the constant bridge \(r,z\) fixed and \(\theta=t/b_*\) give a complete null geodesic. A null ray can stay there even though every event is accessible. Trapping alone is insufficient to explain invisibility. An analytic-in-time comparison with the same trapped ray is given in Section~\ref{sec:analytic}.

\clearpage
\chap{The exterior algebra}{What even the full exterior misses}\label{sec:quantum}
Let \(P=\Box_g+\mu^2\), \(E=G_{\rm ret}-G_{\rm adv}\). On real compact tests modulo \(P\test(M)\) use \(\sigma(k,f)=\int(Ek)f\,\dd\vol_g\) and
\[
 W(k)W(f)=\e^{-\ii\sigma(k,f)/2}W(k+f),\qquad W(k)^*=W(-k).
\]
Green operators and the Cauchy-data symplectic description are standard \cite{BGP}. For any bounded open time interval choose a smooth step \(\eta\) rising there. Then \(k=P(\eta u)\) has compact support in that time interval and the spatial block. Uniqueness gives \(G_{\rm ret} k=\eta u\), \(G_{\rm adv} k=(\eta-1)u\), so \(Ek=u\). Any such interval gives the same Weyl label.

\topic{A norm obstruction in every representation}
Write \(D(a)=\varrho(W(ak))\). Direct multiplication gives
\[
 D(a)^*\varrho(W(f))D(a)=\exp\!\left(\ii a\int uf\,\dd\vol_g\right)\varrho(W(f)).
\]
Thus \(D(a)\in\A_\varrho(X)'\). In any prescribed open region \(Y\) meeting the nonzero set take \(f\in\test(Y)\) with \(\sigma(k,f)=1\) by rescaling a real bump. For \(a=\pi\) the displayed conjugation negates \(W_f=\varrho(W(f))\). For any \(T\in\A_\varrho(X)\),
\[
 2=\|W_f-(-W_f)\|\le\|W_f-T\|+\|T+W_f\|=2\|W_f-T\|.
\]
Zero attains the bound. Hence \(\operatorname{dist}(W_f,\A_\varrho(X))=1\). This uses only bounded unitaries, even if the representation is nonregular.

\topic{A bit with the same even observables}
Choose a centred pure quasifree Hadamard state with GNS vector \(\Omega\). One construction deforms from a flat auxiliary past to a neighbourhood of a Cauchy slice, transports the vacuum data and solves on the original spacetime. The Cauchy isomorphism preserves purity and the Hadamard property propagates \cite{GW,Rad}. No asymptotic vacuum of the periodic spacetime is assumed.

Write \(\varrho(W(sf))=\exp(\ii sQ)\) and choose a nonzero real even \(F\in C_c^\infty((-1/2,1/2))\). The vacuum law of \(Q\) is Gaussian with strictly positive variance by the nonzero symplectic pairing. Thus the vectors
\[
 \Psi_*=\frac{F(Q)\Omega}{\|F(Q)\Omega\|},\qquad \Psi_\pm=D(\pm1)\Psi_*
\]
exist. Their restrictions to \(X\) are identical, while \(D(a)^*QD(a)=Q+a\) puts their spectral distributions in disjoint half-lines. The effect \(\one_{(0,\infty)}(Q)\in\A_\varrho(Y)\) distinguishes them perfectly. Global field parity exchanges the two vectors up to phase. Every parity-even measurement considered by itself has identical statistics, including the mean stress tensor with a common prescription. This does not imply equality on the algebra jointly generated by all even observables and the exterior.

\topic{Regularity and purity}
In the oscillator of the one-particle label of \(f\), multiplication of the vacuum Gaussian by \(F\) gives a Schwartz vector. Orthogonal modes remain in the vacuum. Displacement uses at most one more complex mode. The associated spacetime profiles are smooth, since smearing either entry of a Hadamard two-point distribution with a test leaves a smooth function by the absence of a zero covector leg in its wavefront set \cite{Rad}. The two-point changes are finite sums of smooth products. The vectors therefore give Hadamard states and purity follows from irreducibility. This completes Theorem~\ref{main}.\hfill\(\square\)

\clearpage
\topic{A simpler detector}
For the unfiltered coherent pair \(D(\pm a)\Omega\), take \(Q\) with the same normalisation and let \(s^2=\langle\Omega,Q^2\Omega\rangle\). A threshold test at zero with equal priors succeeds with probability
\[
 \tfrac12\big[1+\erf(|a|/(\sqrt2 s))\big].
\]
The two distributions are Gaussians with means \(\pm a\) and variance \(s^2\). The mean classical energy is \(a^2{\cal E}_t(u)\). This is the energy of the displacement only. At finite amplitude these coherent states do not give a perfect bit. The spectral filters above supply exact discrimination. Every exterior protocol described by the exterior algebra has success \(1/2\) for either pair.

\begin{prop}[A small eternal laboratory]\label{exteq}
In any quasifree representation with test-continuous covariance, \(\A_\varrho(O)=\A_\varrho(X)\) in Theorem~\ref{main}. More generally this holds for a connected static exterior of the form \(\R\times V\) with time-independent coefficients and a nonempty open laboratory \(\R\times U\subset\R\times V\).
\end{prop}
\begin{proof}
A continuous real linear functional on the completed real one-particle labels gives, on composition with the test map, a distributional solution of \(P\psi=0\). If it annihilates the laboratory labels it vanishes on \(O\). In the static exterior every point belongs to the timelike envelope there. Follow a compact spatial path from a laboratory point, retrace it and allow enough time. Contract the excursion along the same path. Time-analytic unique continuation in this open spacetime \cite[Theorem 3.2]{St} gives vanishing on \(X\). Real Hahn--Banach separation gives equality of the closed label spaces. Continuity of the quasifree Weyl representation on these labels gives equality of von Neumann algebras \cite[Theorem 5.1]{St}. No normality comparison of distinct representations is needed.
\end{proof}

\subsection{A two-level probe with a finite signal}
The spectral effect used in the proof is an ideal measurement. For a finite probe take a qubit initially in \((|0\rangle+|1\rangle)/\sqrt2\) and apply a controlled \(\exp(\ii bQ)\) on its second component. This is a gate in the algebra of the probe and the chosen field region. A calibrated measurement of the probe's \(y\)-Pauli operator has opposite mean signals for the two coherent preparations. Their characteristic functions are
\[
 \langle\e^{\ii b Q}\rangle_\pm=\e^{-b^2s^2/2}\e^{\pm\ii b a}.
\]
Choosing the assignment of the two outcomes gives
\[
 P_{\rm probe}=\tfrac12\left(1+\e^{-b^2s^2/2}|\sin(ba)|\right).
\]
For \(a>0\), \(b=\pi/(2a)\) yields \(P_{\rm probe}=\tfrac12(1+\e^{-\pi^2s^2/(8a^2)})\). Reaching error at most \(0<\delta_0<1/2\) with this choice requires
\[
 a^2{\cal E}_t(u)\ \ge\
 \frac{\pi^2 s^2 {\cal E}_t(u)}{8\log(1/(1-2\delta_0))}.
\]
The right side uses the unit-response normalisation of \(f\). With a test of zero response the two means coincide and this procedure gives no advantage. In particular every exterior test has zero response. The formula prices displacement at the given noise variance, with the work of preparing the reference and implementing the gate excluded.

\clearpage
\chap{The flat limit}{How close to flat space can the example be?}\label{sec:limit}
Uniform closeness, small derivatives on a fixed ball, and low curvature after increasing the size of the experiment give three different answers.

\begin{prop}[Uniform approximation on a fixed ball]\label{Czero}
Fix a physical mass \(\mu\ge0\). There are examples as in Theorem~\ref{main} with a common ball of radius \(2\) and \(\sup_{t,x}\|h_t-\delta\|\to0\), allowing the period to vary. The same examples approach the flat metric uniformly in spacetime \(C^{0,\alpha}\) for each \(0<\alpha<1/2\).
\end{prop}
\begin{proof}
In the unscaled coordinates let \(H=h_{J_0}\downarrow0\), \(D_0=1/H\) and use mass \(\mu H\). All large-index estimates above are uniform on bounded mass intervals. Start the bridge at \(r_0=1+H\), interpolate to \(b_*=1+2H\) over length \(H\), with a fixed rescaled cutoff, and choose the first extremum after a short constant interval of length \(H\). The extra wait is at most \(\pi/\sqrt{\kappa_{J_0}^2-m_{J_0}^2/b_*^2}=O((\kappa_{J_0}\sqrt H)^{-1})=o(H)\). The full block with buffers of length \(O(H)\) lies in \(r=1+O(H)\). Choose buffer interpolations on fixed fractions of \(H\).

In the Euclidean orthonormal coframe \(\dd r,r\dd\theta,(D_0+r\cos\theta)\dd z\), all length ratios are \(1+O(H)\). The flux correction and its first derivatives are smaller than any power of \(H\), since \(\Lambda_{J_0}\) grows geometrically and powers of \(D_0\) are harmless. The changes of length ratios in the buffers are \(O(H)\) over width comparable to \(H\), with first derivatives bounded. Derivatives of the coframe expressed in Cartesian coordinates are bounded since \(r\) stays near one and \(D_0-r\) is large. Thus the Cartesian component error is \(O(H)\) and its spacetime gradient is \(O(1)\).

Now shrink every length and time by \(H\), i.e. take \(g'=H^2d_H^*g\) with \(d_H(t,x)=(t/H,x/H)\), and \(u'=u\circ d_H\). The new mass is \(\mu\), the period is \(2\pi H\), and the block lies inside radius \(H(D_0+1+O(H))<2\). The error remains \(O(H)\) and its gradient is \(O(1/H)\). Bounding each increment by the smaller of \(O(H)\) and \(O(|\Delta(t,x)|/H)\), using Euclidean distance in spacetime, gives the claimed \(O(H^{1-2\alpha})\) seminorm.
\end{proof}

\topic{A different scaling}
For a fixed massless example use \(L^2d_L^*g\) with \(L\to\infty\). Curvature and its \(j\)th covariant derivatives in frames adapted to the slices are \(O(L^{-2})\) and \(O(L^{-2-j})\). Both the period and diameter grow by \(L\). The uniform metric error stays the same. One can first choose a small uniform error and then dilate for small curvature, at the cost of increasing size.

\begin{thm}[Exterior uniqueness from null convexity]\label{convex}
On \(\R^{1+3}\) suppose the metric is synchronous, uniformly equivalent on slices to Euclidean space and flat outside \(K=\{|x|\le R\}\). Suppose every null geodesic parametrised by \(t\) satisfies in \(K\)
\begin{equation}\label{escape}
 \tfrac12\frac{\dd^2}{\dd t^2}|x(t)|^2=|\dot x|^2+x\cdot\ddot x\ \ge c_0>0 .
\end{equation}
For a scalar wave operator with this principal geometry and smooth lower terms, no nonzero distributional solution can vanish on the entire exterior for all time. For the Klein--Gordon net in continuous quasifree representations the exterior then generates the global algebra. The same uniqueness holds for any smooth positive conformal rescaling, in particular for exact Minkowski cones.
\end{thm}
\begin{proof}
Compact spatial confinement and \eqref{escape} are incompatible for a full null geodesic. For completeness of this argument, on any bounded time interval the coordinate velocity is bounded and the geodesic equation with parameter \(t\) has bounded smooth coefficients on the traversed compact set. A ray can be continued to the next finite time. This uses no affine completeness. Every ray reaches the exterior. Propagation of singularities for real principal type operators \cite{DH} therefore makes a solution supported in the cylinder smooth. Indeed a singular covector would be null and propagate to a region where the distribution vanishes.

Choose a support point \((t_0,x_0)\) with \(x_0\ne0\), possible for a nonzero smooth solution. For a small positive \(\delta_1<c_0\), maximise
\[
 F(t,x)=|x|^2-\delta_1(t-t_0)^2
\]
on its support. The maximum exists, is positive and has \(x\ne0\). Its level surface is noncharacteristic since \(\delta_1^2(t-t_0)^2<\delta_1 |x|^2\) and \(\delta_1\) can be taken below the uniform lower bound for \(h_t^{-1}\). Along every tangent null ray the second derivative of \(F\) is at least \(2(c_0-\delta_1)>0\). At tangency a reparametrisation changes this derivative only by a positive square. This is the strict pseudoconvexity condition for continuation \emph{from} \(F>F_{\max}\) \cite[Theorem 2.2, Section 2.1]{LL}. Local uniqueness removes the maximum point from the support, a contradiction.

Conformal rescaling preserves the unparametrised null geodesics, and the coordinate-time curves and tangency tests used above. Equivalently multiply the rescaled equation by the conformal factor squared to recover the principal part. The algebra assertion follows by the same real separation argument as in Proposition~\ref{exteq}.
\end{proof}

\topic{A quantitative obstruction to small first derivatives}
Suppose \(\delta/2\le h_t\le2\delta\). Let \(D\) bound the operator norms of \(\partial_t h\) and of \(\partial_v h\) for spatial Euclidean unit vectors \(v\). For \(v=\dot x\) null-normalised, \(1/2\le|v|^2\le2\). The time-parametrised geodesic equation gives
\[
 \ddot x=-\Gamma(h)(v,v)-h^{-1}(\partial_t h)v
           +\tfrac12(\partial_t h)(v,v)v .
\]
The three terms have bounds \(3D|v|^2,\,2D|v|,\,D|v|^3/2\). Consequently \(|\ddot x|\le7D|v|^2\), so \(7RD<1\) suffices for \eqref{escape}. A hidden wave forces \(7RD\ge1\) under these conventions. This is a sufficient test in specified coordinates. It is not a sharp invariant threshold. In particular the finite-duration examples with Minkowski cones cannot simply be repeated to obtain the present exterior result.

\chap{Field energy}{A cost for a classical signal}\label{sec:cost}
A small coefficient error can multiply arbitrarily large field derivatives. One can quantify this effect without controlling any derivative of the metric. Write \(\|\cdot\|_2\) for the Euclidean spatial norm.

\begin{prop}[A bound at fixed radius]\label{cost}
Assume \(\epsilon=\sup\|h_t-\delta\|\le1/2\). Let a smooth minimally coupled wave of mass \(\mu\) vanish outside the radius \(R\) ball for all time and have \({\cal E}_*=\sup_t{\cal E}_t(u)<\infty\). Then
\begin{equation}\label{costeq}
 \sup_t\|u(t)\|_2\le C_{\mu R}\,\epsilon R\,\sqrt{{\cal E}_*}.
\end{equation}
In particular a fixed nonzero response of a fixed smooth spacetime smearing at fixed \(R,\mu\) costs at least order \(\epsilon^{-2}\) in supremum classical energy.
\end{prop}
\begin{proof}
Scale to \(R=1\), replacing the mass by \(\mu R\). Put \(w=\sqrt{\det h}\). In Cartesian coordinates the exact equation becomes
\[
 (\partial_t^2-\Delta+\mu^2)u=\partial_t F_0+\Div F+F_1,\qquad
 F_0=(1-w)u_t,\quad F=(wh^{-1}-I)\nabla u,\quad F_1=\mu^2(1-w)u .
\]
All three terms before differentiation are supported in the ball and bounded in spatial \(L^2\) by \(C_\mu\epsilon\sqrt{{\cal E}_*}\), by the mean value theorem on uniformly positive matrices. Poincar\'e also controls \(\|u\|_2\) there.

Write \(S(s)=\sin(s\omega)/\omega,\ C(s)=\cos(s\omega),\ \omega=\sqrt{-\Delta+\mu^2}\). Duhamel from \(t-T\) to \(t\), integrating the time derivative by parts, gives free data terms
\[
 C(T)u(t-T)+S(T)(u_t-F_0)(t-T)
\]
and the integral over \(0<s<T\) of
\[
 C(s) F_0(t-s)+\nabla S(s)\cdot F(t-s)+S(s)F_1(t-s).
\]
Restrict both the input and output of the propagators to the unit ball. On \(0\le s\le3\), the Fourier multipliers have norms bounded by \(1,1,s\) for \(C,\nabla S,S\), before restriction. Beyond 3 the massless kernels vanish by the three-dimensional light-cone formula. For positive mass the kernel of \(S(s)\), away from that cone at \(\rho=|x-y|\le2\), is
\[
 -\frac{\mu J_1(\mu\sqrt{s^2-\rho^2})}{4\pi\sqrt{s^2-\rho^2}} .
\]
For example, the full retarded kernel is \(\delta(s-\rho)/(4\pi \rho)\) plus this term on \(s>\rho\). Substitution into the radial equation verifies it. In the variable \(z=s^2-\rho^2\) the interior equation is \(4zF''+8F'+\mu^2 F=0\) and the jump \(4F(0)=-\mu^2/(2\pi)\) cancels the mass applied to the cone term. The tail has zero initial data.

This kernel and its first time and space derivatives are \(O_\mu(s^{-3/2})\) by the fixed-order Bessel estimates \cite{DLMF}. Finite ball volume gives the same operator bound. Thus the free terms tend to zero on the ball and the integral has an integrable operator majorant. Sending \(T\to\infty\) proves the estimate. Undoing the scaling restores the factor \(R\). For a test \(f\), apply Cauchy--Schwarz in space and integrate in time to bound \(|\int uf\,\dd\vol_g|\) by \(C\|f\|_{L^1_tL^2_x}\sup_t\|u\|_2\).
\end{proof}

A unit symplectic pair of such confined solutions \(u,v\) must consequently satisfy
\begin{equation}\label{paircost}
 1=\left|\int (u v_t-v u_t)\,\dd\vol_{h_t}\right|
 \le C_{\mu R}\epsilon R\sqrt{{\cal E}_*(u){\cal E}_*(v)} .
\end{equation}
The arithmetic mean energy of the pair is at least \(c_{\mu R}/(\epsilon R)\). These statements concern classical energies and specified signals. A bound for arbitrary quantum measurements under a physical preparation budget would require additional work.

\chap{Stability}{Two ways to lose exact privacy}\label{sec:analytic}

\begin{prop}[Analytic approximants]\label{analytic}
There are arbitrarily small smooth periodic changes of the metric of Theorem~\ref{main} preserving the exact flat exterior and the trapped bridge ray for which \(\A_\varrho(O)=\A_\varrho(M)\) in every continuous quasifree representation.
\end{prop}
\begin{proof}
Convolve the spatial tensor in \(t\) with the normalised periodic heat kernel for a small positive parameter. The average retains positive bounds, the time-independent bridge and the exterior. It converges in every smooth norm over a period, and its Fourier series has Gaussian decay with every fixed number of spatial derivatives. The coefficients of the wave equation are locally analytic in time, including the inverse metric and volume terms. The envelope is still all of \(M\). Apply \cite[Theorems 3.2 and 5.1]{St}. In particular a nonzero solution cannot remain hidden even from \(O\).
\end{proof}
For fixed nonzero Cauchy data of the original mode, every approximant has some nonzero laboratory response. On each fixed compact time interval the perturbed wave converges smoothly to the original by Cauchy stability. In fact for a fixed test in \(X\) the response is \(O(\|g'-g\|_{C^2})\) on a common finite domain under uniform hyperbolicity and smooth bounds. The difference has zero initial data and source \((P_g-P_{g'})u\), so the finite-time energy inequality and integration in time give the estimate. The constant may grow with the time interval. No uniform leakage time follows from density.

\begin{prop}[A perturbation with a first-order signal]\label{leak}
For the metric and a real hidden wave of Theorem~\ref{main} there is a smooth spatial metric perturbation supported in a bounded time interval inside the block, preserving its volume density, which produces a nonzero exterior response to first order for the same past data. A switched classical cubic interaction can do so as well.
\end{prop}
\begin{proof}
There is a future null ray from an open part of the wave to the exterior. To see it, start at \(r_e\), \(\theta=0\), with outward radial velocity. In the static buffer constant angles solve the geodesic equations and beyond it the ray continues straight out to \(X\). By finite-time continuous dependence the same escape holds with nearby initial data just inside the boundary. Choose a pure-mode interval there and a phase for which \(u\ne0\) and its spatial gradient is nonzero. Let \(B\) be a small spacetime neighbourhood of this point where both hold, and \(Y\Subset X\) a neighbourhood of a later point of the ray, wholly to the future in coordinate time.

Some real \(f\in\test(Y)\) has \(v=G_{\rm adv}f\) with nonzero spatial derivative somewhere in \(B\). Otherwise every spatial derivative of the advanced kernel would vanish on \(B\times Y\). This contradicts the wavefront relation of the causal propagator along that null ray \cite{DH,WF}. On the time-ordered product the kernel equals the causal kernel up to sign, and a null covector has a nonzero spatial component. Differentiation in that component is microlocally elliptic there.

Let \(S^{ij}\) be a symmetric, spatially trace-free variation of \(h^{ij}\) supported in \(B\). Exponentiating the associated self-adjoint trace-free endomorphism gives a positive inverse metric family with determinant unchanged. For zero variation of the initial data the differentiated equation is \(P\dot u=w^{-1}\partial_i(wS^{ij}\partial_j u)\), \(w=\sqrt{\det h}\). Differentiability on the finite interval follows by the energy inequality applied to difference quotients. Thus
\begin{equation}\label{resp}
 \left.\frac{\dd}{\dd s}\right|_{0}\int f u_s\,\dd\vol_g
 =-\int S^{ij}\partial_i v\,\partial_j u\,\dd\vol_g .
\end{equation}
The trace-free part of the symmetrised gradient product is nonzero where both gradients are nonzero. The symmetrised product has rank at most two, so it cannot be a nonzero multiple of a three-dimensional metric, and the symmetrised product itself cannot vanish. A bump times that trace-free part with raised indices makes \eqref{resp} nonzero.

For \(Pu_s+s b u_s^3=0\) the derivative is \(-\int v b u^3\,\dd\vol_g\). Choose \(b\ge0\) supported where \(vu^3\) has strict sign. Such a subset exists by the nonzero derivative of \(v\). Smooth dependence for small \(s\) on this fixed interval follows also by contraction of the retarded integral equation in a high Sobolev norm, where multiplication is bounded. Opposite past data give opposite responses.
\end{proof}
These are existence tests for a particular preparation. They neither remove every hidden mode under every perturbation nor establish a theorem about an interacting quantum field.

\clearpage
\chap{Gravitational cost}{Can ordinary positive-energy matter source this geometry?}\label{sec:gravity}
Use \(G_{ab}=8\pi G_N T_{ab}\) with zero cosmological constant, \(\Ric_{ij}=2h_{ij}\) on the unit round three-sphere, and \(\Ric_{00}=0\) for a static product. The scalar in Theorem~\ref{main} is initially a test field. The stress required for the background is a different object.

\begin{prop}[An obstruction independent of the interpolation]\label{pm}
A nonflat, complete, exactly Euclidean-outside-compact spatial slice of the construction has negative effective normal energy density somewhere. In particular the flat-exterior examples fail the weak and dominant energy conditions.
\end{prop}
\begin{proof}
Time independence of the spatial volume density implies that the second fundamental form \(k\) has trace zero. With \(n=\partial_t\), the constraint gives
\[
 16\pi G_N T(n,n)=R(h)+(\tr_h k)^2-|k|_h^2=R(h)-|k|_h^2 .
\]
If the left side were everywhere nonnegative the slice would have nonnegative scalar curvature. Its ADM mass is zero. Riemannian positive mass rigidity in three dimensions \cite{PM} forces the slice to be Euclidean. But the constant bridge has a nonconstant closed spatial geodesic, impossible in Euclidean space. This argument works on every slice here.
\end{proof}

\begin{prop}[A negative complete-ray integral]\label{anec}
The ordered buffer interpolation in Section~\ref{sec:close} can be chosen to violate the averaged null energy condition on a complete null geodesic.
\end{prop}
\begin{proof}
In the outer zero-wave buffer finish matching the first angular length to \(r\) before \(r_1\) and change only the second length over \(r_1<r<r_2\). Write \(x=r\cos\theta,\ y=r\sin\theta\) in the meridional plane. On this part and the adjacent product region the metric is
\[
 \dd t^2-\dd x^2-\dd y^2-c(x,y)^2\dd z^2,\qquad
 c=D_0+x\chi\!\left(\sqrt{x^2+y^2}\right),
\]
where \(\chi\) rises from zero to one on the indicated interval. Take a positive \(a<r_1\) above the radius where the first matching finished. Then \(t=y=s,\ x=a,\ z=0\) is affinely null, extending straight into both flat ends. It is the Cartesian line with first coordinate \(D_0+a\) and third coordinate \(s\). It never intersects the active block. The meridional coordinates along this line extend past the toroidal chart by the flat exterior.

The only varying length is \(c\). The connection components \(\Gamma^z_{iz}=\partial_i c/c\), \(\Gamma^i_{zz}=-c\partial_i c\) for \(i=x,y\) give \(\Ric(\dot\gamma,\dot\gamma)=-c''/c\) along the line. The function \(c(s)\) is positive, nonconstant and constant for large \(|s|\). Consequently
\begin{equation}\label{anecid}
 8\pi G_N\int_{\R} T(\dot\gamma,\dot\gamma)\,\dd s
 =-\int_{\R}\left(c'/c\right)^2\dd s<0.
\end{equation}
\end{proof}
This rules out even pointwise null energy for that explicit join. It makes no claim of achronality, or of a negative average for every possible join. Both gravitational tests refer to the total source required by Einstein's equation. Neither attributes negative energy to the classical scalar displacement.

\clearpage
\begin{center}
{\large\bfseries\color{ink} Extensions}\par\smallskip
{\small\itshape Two real solutions, a quantum memory and a closed-universe model}
\end{center}
\chap{The paired construction}{Can a whole oscillator be invisible?}\label{sec:pair}
One classical solution gives a commuting family of displacements. That argument alone does not provide two noncommuting observables in the exterior commutant. We now construct two waves for the \emph{same real metric}. A complex function below is only a way of keeping track of two solutions of one real scalar equation.

\begin{thm}[A confined symplectic plane]\label{pair}
For each fixed \(\mu\ge0\), Theorem~\ref{main} admits a variant with two real waves \(u_1,u_2\) confined to the same block for all time and normalised by
\[
 \Omega(u_1,u_2)=\int (u_1\partial_tu_2-u_2\partial_tu_1)\,\dd\vol_{h_t}=1 .
\]
Both are \(2\pi\)-periodic. The fixed-radius approximation of Proposition~\ref{Czero} remains possible with variable period. The metric in this variant can be chosen independent of \(z\) throughout the active block.
\end{thm}

\subsection{The compatibility that a second wave introduces}\label{sec:compat}
On a general static product patch write
\[
 h_0=\dd r^2+b(r)^2\dd\theta^2+c(r)^2\dd z^2,\quad
 B_0=h_0^{-1},\quad w=bc,\quad y=(\theta,z).
\]
Here and below matrix identities are in the given coordinate basis. In a transition strip use
\[
 U=A_d\e^{\ii\psi_d}+\zeta A_w\e^{\ii\psi_w},\qquad
 \psi_i=\lambda_i t+k_i\cdot y,\qquad k_i\in\mathbb Z^2 .
\]
Suppose the two uncut waves solve the static equation, i.e.
\[
 A_i''+(w'/w)A_i'+
 \left(\lambda_i^2-\mu^2-k_{i1}^2/b^2-k_{i2}^2/c^2\right)A_i=0 .
\]
The residual is \(E\e^{\ii\psi_w}\) with \(E=-2\zeta' A_w'-(\zeta''+(w'/w)\zeta')A_w\). We want a real symmetric inverse spatial metric \(B\) with the same determinant as \(B_0\) and
\begin{equation}\label{newflux}
 (B-B_0)\nabla U=J,\qquad
 J=-\ii E\e^{\ii\psi_w}(0,\ell)^T,\qquad
 \ell\cdot k_d=0,\quad\ell\cdot k_w=1 .
\end{equation}
The two angular vectors must be nonparallel. Since \(J^r=0\), even a strip-dependent choice of \(\ell\) produces \(w^{-1}\Div(wJ)=E\e^{\ii\psi_w}\). The reality and symmetry requirement imposes
\[
 \operatorname{Im}\big(\nabla\overline U\cdot J\big)=0 .
\]
Indeed a real symmetric matrix is Hermitian on complex columns. Here the dominant angular contribution vanishes by perpendicularity and the weak one is \(-\zeta A_w E\), real. A flux pointing only along the weak angular vector would usually fail this test.

\begin{lem}[Completing the inverse metric]\label{complete}
On a strip with positive dominant amplitude set
\[
 p=\e^{-\ii\psi_d}\nabla U/A_d,\qquad q=\e^{-\ii\psi_d}J/A_d,\qquad
 P=(\Re p,\Im p),\quad Q=(\Re q,\Im q),\quad T=[P,e_z],
\]
where \(e_z=(0,0,1)^T\). If \(T\) is invertible and \(L=P^T(B_0P+Q)>0\) is symmetric, there is a positive symmetric \(B\) solving \eqref{newflux} with \(\det B=\det B_0\). It equals \(B_0\) wherever \(Q=0\).
\end{lem}
\begin{proof}
The phase was removed after differentiation. It rotates both column pairs by the same angle. The compatibility condition says \(P^TQ\) is symmetric. Set \(a=(B_0P+Q)^Te_z\). Define \(B\) by
\begin{equation}\label{schur}
 T^TBT=\begin{pmatrix}
 L&a\\
 a^T&a^TL^{-1}a+(\det T)^2\det B_0/\det L
 \end{pmatrix}.
\end{equation}
The first two columns are \(T^T(B_0P+Q)\). The positive Schur complement fixes the determinant and positivity. If \(Q=0\), \(B_0\) obeys all the same conditions, which determine the last entry uniquely.
\end{proof}

\subsection{A product collar and the second real wave}
Use \(b=r,\ c=D_0\) and the original annuli with
\[
 k_j=(m_j,1),\quad
 \kappa_j=\sqrt{\lambda_j^2-\mu^2-D_0^{-2}},\quad
 m_j=\lceil\kappa_j(1+1.12h_j)\rceil .
\]
The estimates of Section~\ref{sec:ann} apply with this effective mass. In particular adjacent \(m_j\)'s differ for sufficiently large \(j\). Choose \(\ell=(1,-m_d)/(m_w-m_d)\). The dominant columns of \(P\) are
\[
 (A_d'/A_d,0,0)^T,\qquad (0,m_d,1)^T .
\]
Their first two rows are invertible with polynomial bounds on the inverse. The correction to these columns and the entries of \(Q\), with any fixed number of derivatives, are polynomially bounded times \(\e^{-c\Lambda_j}\). In particular \(T\) is invertible and the leading block \(L\) is positive. One can see uniform control by dividing the first columns of both \(P,Q\) by \(A_d'/A_d\) and their second columns by \(m_d\). This leaves the equations unchanged and gives leading columns \(e_r,(0,1,1/m_d)^T\). All inversions in \eqref{schur} now stay in compact nonsingular sets for fixed \(D_0\).

Since the map in Lemma~\ref{complete} gives \(B_0\) at \(Q=0\), its difference from \(B_0\) contains the small flux factor, also after any fixed number of differentiations by the product rule. This proves smooth flat extension exactly as in Lemma~\ref{flux}. Determinant equality keeps \(\sqrt{\det h}=w\), so there is no time-density error. Phase differences are independent of \(z\). The metric is thus invariant under the circle action throughout the active block.

Continue the outer mode by the same bridge ODE with the new \(\kappa_{J_0}\) and angular vector \((m_{J_0},1)\). Reflect, match and embed by Section~\ref{sec:close}. The \(z\) dependence of the final flat matching does not enter where \(U\ne0\). For the option \(D_0=1/H\) in Proposition~\ref{Czero}, the inverse-metric eigenvalue \(D_0^{-2}\) tends to zero only polynomially in \(H\). Rescaling the \(z\) coordinate locally by \(D_0\) makes the unperturbed third coefficient one. This costs only powers of \(H^{-1}\) in the flux expressions, absorbed by the same exponential. Renormalise the symplectic pair after dilation.

\topic{Testing nondegeneracy}
Put \(u_1=\Re U,\ u_2=\Im U\) before normalisation. The slice density is independent of the angles throughout the support. Orthogonality of adjacent characters gives
\begin{equation}\label{area}
 \Omega(u_1,u_2)=\int\operatorname{Im}(\overline U\partial_tU)\,\dd\vol_h
 =(2\pi)^2\int w(r)\sum_i\lambda_i\,a_i(r)^2\,\dd r>0 .
\end{equation}
Here \(a_i\) includes all cutoffs, the continuation and the reflected portion. On each patch at most two terms occur. Flatness justifies the convergent integral. Divide both real waves by the square root of the result. For the energy check the extra complex gradient contraction is \(-\zeta A_w E\). Each real component has half its angular integral since the \(z\) frequency is one. Uncorrected terms have constant angular integrals too. This proves Theorem~\ref{pair}.\hfill\(\square\)

\topic{Replication and dynamics}
Any prescribed finite number of disjoint blocks may be installed in one space, with the same period. The supports give zero cross symplectic pairings. Within one block time translation by a period fixes the two-dimensional solution plane pointwise. It preserves the symplectic orthogonal complement by conservation of \(\Omega\). This does not control amplification on that complement or imply an invariant global vacuum.

\chap{The hidden oscillator}{What is stored and how it can be read}\label{sec:memory}
Let \(V\) be any spatial open neighbourhood of the closed wave support in the block, disjoint from the exterior. It can include a narrow zero-wave buffer. Let \(I\) be any nonempty open time interval. The algebra of \(I\times V\) permits apparatus spread over \(V\). A pointlike detector is a stronger restriction.

\begin{thm}[Exact private memory]\label{memory}
In a pure quasifree Hadamard representation of the paired example there is a tensor decomposition
\[
 \HH\simeq L^2(\R)\otimes\HHd,\qquad
 \mathcal B(L^2(\R))\otimes1\subset\A_\varrho(I\times V),\qquad
 \A_\varrho(X)\subset 1\otimes\mathcal B(\HHd).
\]
The same oscillator algebra works in every such time interval. For every \(d\ge2\) there is an exactly recoverable \(d\)-dimensional code of pure Hadamard vector states private from \(X\), including for inputs entangled with an external reference. For any fixed integer \(k\ge2\) one can require that all field correlation functions through order \(k\) agree globally throughout the code. In particular every code state has the same renormalised stress expectation.
\end{thm}
\begin{proof}
Use a step with derivative supported in \(I\), and \(k_i=P(\eta u_i)\). Green's formula gives
\[
 \sigma(k_1,k_2)=\int u_1P(\eta u_2)\,\dd\vol_g
 =\int\eta'(t)\,\Omega(u_1,u_2)\,\dd t=1 .
\]
This sign uses \(E=G_{\rm ret}-G_{\rm adv}\). Both Weyl groups commute with all exterior tests. They form a regular canonical pair. By the finite-dimensional canonical commutation relations with multiplicity \cite{Folland} they generate a full single-oscillator factor with the asserted commutant. Changing the step leaves the labels fixed. This is a fixed subalgebra recurring in arbitrarily short intervals.

\topic{A choice of tensor vectors with controlled singularities}
Start with the original pure quasifree Fock space. In its one-particle space take the finite complex span \(F\) of the two test labels. As a finite real symplectic space it contains the canonical plane. Extend the pair to a symplectic basis by orthogonal symplectic complementation in \(F\). A finite-dimensional metaplectic unitary changes the oscillator coordinates to this basis and acts trivially on the Fock space over \(F^\perp\). In the new coordinates use number states for the first oscillator and the vacuum for all remaining modes. The finite transformation preserves Schwartz vectors in Schr\"odinger coordinates, so all moments of the original finite modes exist. The changed two-point distribution differs from the original by a finite sum of smooth profile products as in Section~\ref{sec:quantum}. Thus any finite number-state superposition used below is Hadamard. This argument also follows from finite-rank stability \cite{FRank}. Irreducibility gives pure global vector states.

\topic{Encoding, decoding and joint privacy}
Let \(J:\C^d\to\HH\) place a \(d\)-dimensional subspace in the first factor and fix the same pure vector in the rest. Then
\[
 J^*TJ=\tau(T)1_d\quad (T\in\A_\varrho(X)).
\]
The formula holds on off-diagonal matrix elements too. Tensoring with an identity proves that the exterior and any reference are in the product of \(\tau\) with the reference marginal. A decoder measures the entire oscillator algebra if necessary. Explicitly identify \(L^2(\R)\) with \(\C^d\otimes\ell^2\) by sending the code basis to \(e_j\otimes e_0\) and completing orthonormal bases. The map \(B\mapsto B\otimes1\) in these coordinates is a unital normal embedding of \(M_d\) in the accessible algebra satisfying \(\iota(B)J=JB\). This gives exact recovery and does not depend on the encoded state.

\topic{A code with identical low-order moments}
Adapt the single-oscillator binomial construction \cite{Bin}. Write \(L=\lfloor k/2\rfloor\) and use number states \(|n\rangle\) of the canonical pair. For \(j=0,\ldots,d-1\) put
\[
 (1+x+\cdots+x^{d-1})^{L+1}=\sum_n w_n x^n,\qquad
 |j_L\rangle=d^{-L/2}\sum_{n\equiv j\bmod d}\sqrt{w_n}\,|(k+1)n\rangle .
\]
At each nontrivial \(d\)th root of unity the polynomial has a zero of order \(L+1\). Applying \((x\partial_x)^b\) for \(0\le b\le L\) and inverting the finite Fourier transform shows \(\sum_{n\equiv j}n^b w_n\) is independent of \(j\). For \(b=0\) it equals \(d^L\).

A normally ordered monomial \((a^*)^p a^q\) of degree \(p+q\le k\) compresses to zero if \(p\ne q\), because the nonzero change of level has magnitude at most \(k\). If \(p=q\) its diagonal is a polynomial of degree \(q\le L\) in the level, so the compression is scalar. Commutation reduces any word to these monomials. Each smeared field is linear in this pair and the remaining field, and the remaining state is fixed. This proves equality of all stated correlation distributions. Point splitting with one prescription gives the stress claim, including derivatives and state-independent geometric terms.
\end{proof}

\subsection{The energy and the measurement of a logical qubit}
For \(d=2,\ k=2\), the two oscillator words are
\[
 |0_L\rangle=(|0\rangle+|6\rangle)/\sqrt2,\qquad |1_L\rangle=|3\rangle .
\]
Every superposition has mean occupation three and the same quadratic moments. Measuring oscillator parity distinguishes the basis, while a phase-sensitive operation is needed to read arbitrary superpositions. The simple code is visible to some higher moments. For instance the fourth-degree observable \((a^*a)^2\) has expectations \(18\) and \(9\).

\begin{prop}[A state-dependent energy difference]\label{numberenergy}
Use the product oscillator vacuum and the same rest vector as reference. For the degree-two qubit code the difference in the integrated mean minimal-field energy relative to that reference is
\[
 \Delta {\cal E}_t=3\,[{\cal E}_t(u_1)+{\cal E}_t(u_2)] .
\]
It is finite, constant for the constructed examples and at least \(c_{\mu R}/(\epsilon R)\) in the regime of \eqref{paircost}.
\end{prop}
\begin{proof}
Let \(Q=\Phi(k_1),\ P_2=\Phi(k_2)\), so \([Q,P_2]=\ii\). Symplectic projection makes the oscillator part of the field \(-u_2 Q+u_1 P_2\). Both quadrature variances increase by three from the vacuum values \(1/2\), while the means and symmetrised covariance remain zero. The smooth two-point difference is therefore \(3\sum_i u_i\otimes u_i\). Apply the quadratic energy density and integrate. The rest terms cancel pointwise, and \eqref{paircost} gives the lower bound.
\end{proof}
This compares states on the same prescribed spacetime. The reference itself need have neither a bounded stress over infinite time nor a finite integrated absolute energy. No statement about all possible encoders follows from this number-state calculation.

\topic{How much can the exterior guess?}
For a uniformly distributed orthogonal basis the best success is \(1/d\). When one half of a maximally entangled pair is encoded, every exterior decoder produces a product \(\rho\otimes1_d/d\) with the reference. Its overlap with the original maximally entangled projector is \(1/d^2\), whereas the interior decoder passes with certainty. Exterior privacy here concerns the free scalar algebra, with global preparation permitted. The existence of a bounded algebraic decoder does not price its construction, distributed control or bandwidth.

\clearpage
\subsection{An ideal transfer circuit and its locality assumptions}\label{sec:swap}
There is a useful way to distinguish a decoder for a spatially distributed memory from a detector at a single point. Take a second oscillator with canonical coordinates \(q,p\), initially independent of the field. In the interaction picture allow controlled displacements generated by the collective field coordinates \(Q,P_2\) in the proof above. Since different oscillator factors commute, the exponentials exist by the joint spectral calculus. Use three successive gates
\[
 U_1=\e^{-\ii Qp},\qquad U_2=\e^{\ii qP_2},\qquad U_3=\e^{-\ii Qp}.
\]
They can use three disjoint time intervals in their displayed order. The freedom to move the steps \(P(\eta u_i)\) in time leaves the same canonical coordinates in each interval. Suppressing identity factors, the Heisenberg transformations are
\[
\begin{array}{c|rrrr}
 \text{after the stated gates}&Q&P_2&q&p\\ \hline
 \text{none}&Q&P_2&q&p\\
 1&Q&P_2-p&q+Q&p\\
 1,2&-q&P_2-p&q+Q&P_2\\
 1,2,3&-q&-p&Q&P_2
\end{array}
\]
For example \(U_1^*qU_1=q+Q\) and \(U_1^*P_2U_1=P_2-p\). The second gate subtracts the current probe position from the field position and adds the current field momentum to the probe momentum. These identities can equivalently be read on Weyl operators to avoid domain questions. The outgoing probe therefore carries the full input oscillator state, including correlations with a reference. The field receives the old probe state up to parity. This is destructive transfer, with no second copy remaining.

\topic{A measurable prediction in the ideal model}
The occupation parity of the outgoing probe reads the two basis words of the degree-two code with unit probability. Before the transfer, for those same words, every POVM with effects in the exterior has equal outcome distributions. The transfer uses the fields throughout \(V\). An observer that physically brings the probe back has used resources outside the exterior algebra.

\topic{What an implementation would require}
The controlled transformations assume calibrated collective couplings or an equivalent distributed apparatus. Algebraic containment in a thin time slab does not show that a single causal device can collect the whole region in that time. In a linear source description, a compact source \(P(\eta u_i)\) has retarded solution \(\eta u_i\), and hence can write one classical displacement with no exterior field. Achieving that exact source requires synchronisation and fine spatial resolution. Replacing it by a point coupling generally changes the prepared solution. These operations should not be read as a protocol for superluminal transport.

\clearpage
\chap{The closed model}{Strict dominant energy in a closed universe}\label{sec:round}
The obstruction in Proposition~\ref{pm} uses the Euclidean end. A different geometry lets us keep the all-time observation question while changing that hypothesis. Consider the Einstein static metric \(g_0=\dd t^2-h_{\rd}\) on \(\R\times S^3\), with unit round spatial metric. On a torus chart,
\[
 (Z_1,Z_2)=(\sin r\,\e^{\ii\theta},\cos r\,\e^{\ii z})\in\C^2,\quad
 0<r<\pi/2,\qquad
 h_{\rd}=\dd r^2+\sin^2r\,\dd\theta^2+\cos^2r\,\dd z^2 .
\]
We work away from the collapsed circles at either end.

\begin{thm}[A compact cosmology]\label{round}
Given \(\mu\ge0\) and a Gevrey order \(s>1\), there are smooth periodic metrics \(g_M=\dd t^2-h_M\) converging to \(g_0\) uniformly with every derivative on \(\R\times S^3\) as \(M\to\infty\) through integers. For each member the coefficients and a confined symplectic pair of mass \(\mu\) can be taken in \(G^s\). They admit a common period \(2\pi/\nu_M\to2\pi\), without a claim about least periods. The metric is static and round, and both waves vanish, off the fixed band
\[
 K_c=\{r_-\le r\le\pi/2-r_-\},\qquad r_-=\pi/8 .
\]
In the pure quasifree Hadamard setting the entire exterior \(X_c=\R\times(S^3\setminus K_c)\) misses the oscillator of Theorem~\ref{memory}. Every nonempty open exterior laboratory over all time has timelike envelope equal to spacetime. The effective source \(G[g_M]/(8\pi G_N)\) satisfies the strict dominant energy condition for all sufficiently large \(M\).
\end{thm}
The exterior in this theorem has two components. Strict inclusion holds even for their joint algebra. No equality between the two separate exterior laboratories is assumed. The proof also works for \emph{any fixed} \(0<r_-<\pi/4\). Constants and the index threshold can depend on that choice.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=11cm,y=1cm,font=\small]
\fill[slate!9](0,0) rectangle (1,.82);
\fill[pale](.25,0) rectangle (.75,.82);
\fill[teal!55](.25,0) rectangle (.31,.82) (.69,0) rectangle (.75,.82);
\draw[slate] (0,0) rectangle (1,.82);
\foreach \x/\lab in {0/0,.25/{\pi/8},.5/{\pi/4},.75/{3\pi/8},1/{\pi/2}}
 \draw[slate] (\x,.82)--(\x,-.06) node[below]{\(\lab\)};
\node at (.125,.41){Exterior};
\node at (.875,.41){Exterior};
\node at (.405,.41){Mode};
\node at (.595,.41){Mode};
\draw[teal,->] (.19,1.3) node[left]{Switches} --(.28,.85);
\draw[teal,->] (.81,1.3) node[right]{Switches} --(.72,.85);
\draw[rust,->] (.5,1.30) node[above]{Exchange the two angles} --(.5,.85);
\end{tikzpicture}
\caption{Hopf radius of the unit three-sphere. Only the two narrow strips require a time-dependent metric. A single exact round harmonic crosses the middle. Widths are schematic.}
\end{figure}

\clearpage
\subsection{The central mode and the turning radii}
Write \(w=\sin r\cos r\), \(W(r)=1/w^2\). The function \(W\) is strictly decreasing with nonzero derivative near \(r_-\). At the centre we use the exact mode
\begin{equation}\label{hopfmode}
 A_0(r)=\left(\frac{w(r)}{w(r_0)}\right)^M,\quad k_0=(M,M),\quad
 \lambda_0=\sqrt{4M(M+1)+\mu^2},\qquad
 \nu=\nu_M=\lambda_0/(2M+1).
\end{equation}
Here \(r_0=r_-+h\) with small fixed \(h>0\). Substituting \(A_0'/A_0=M(\cot r-\tan r)\) into the radial equation gives the eigenvalue \(4M(M+1)\). Equivalently \((Z_1Z_2)^M\) is a homogeneous harmonic polynomial of degree \(2M\) restricted to \(S^3\). It is invariant under reflection \(r\mapsto\pi/2-r\) with the two angles exchanged. In particular no approximate frequency matching at the centre is required.

Take \(1<\sigma<s\) and an integer \(p>3\) so large that \(\sigma+3/(p-3)<s\). Put \(\beta=1.08,\ q=\beta^{-2/p},\ n_j=q^{-j/2}\) and
\[
 r_j=r_-+h q^j,\quad d_j=(1-q)h q^j,\quad
 I_j=[r_{j+1},r_j],\qquad \tau_j=r_j+3d_j .
\]
For \(i\ge1\) set
\[
 m_i=\lceil M\beta^i\rceil,\quad k_i=(m_i,m_i+1),\quad
 V_i(r)=\frac{m_i^2}{\sin^2 r}+\frac{(m_i+1)^2}{\cos^2r}.
\]
Round down, setting \(\lambda_i=\nu\lfloor\sqrt{V_i(\tau_i)+\mu^2}/\nu\rfloor\). For all sufficiently large \(M\), \(V_i\) is strictly decreasing throughout the padded region since \(V_i'/m_i^2=W'+O(1/m_i)\). Thus \(D_i^2\ge V_i(r)-V_i(\tau_i)>0\) on the real working interval. The error in frequency is less than \(\nu\). All modes have period \(2\pi/\nu\). The ODE for the positive radial branch is
\begin{equation}\label{radial}
 A_i''+(w'/w)A_i'-D_i^2 A_i=0,\qquad
 D_i^2=V_i(r)+\mu^2-\lambda_i^2
       =m_i^2[W(r)-W(\tau_i)]+O(m_i).
\end{equation}
The remainder is uniform in a fixed small complex neighbourhood of the working radii, since \(\nu\to1\), the rounding error in frequency is bounded, and the difference \(V_i-m_i^2 W\) is analytic of size \(O(m_i)\).

The order of choices matters. Fix \(r_-,s,\sigma,p\), then take \(h>0\) small so that the working radii and a small padding lie in \(0<r<\pi/4\). Finally increase \(M\), keeping \(h\) fixed. All estimates below are uniform in the infinitely many strip indices. Indeed
\[
 -W'(r_-)=16\cos(2r_-)/\sin^3(2r_-)>0,\quad
 d_i=(1-q)h n_i^{-2},\qquad M n_i^p\le m_i<M n_i^p+1 .
\]
Thus \(\inf_{i\ge1}m_i d_i^{3/2}\ge M[(1-q)h]^{3/2}\). The assertion does not allow sending the band width to zero at fixed \(M\).

\clearpage
\begin{lem}[Positive radial branches]\label{ode}
For small fixed \(h\) and large \(M\), on \(I_i\cup I_{i-1}\), \(i\ge1\), there exist positive amplitudes solving \eqref{radial} with
\[
 D_i\asymp m_i\sqrt{d_i},\qquad
 A_i'/A_i=D_i\big(1+O((m_i d_i^{3/2})^{-1})\big).
\]
The logarithmic derivative is holomorphic on complex discs of radius \(c d_i\) about the working interval and bounded there by \(C m_i\sqrt{d_i}\). Its reciprocal is bounded by \(C/(m_i\sqrt{d_i})\).
\end{lem}
\begin{proof}
Set \(x=(r-r_{i+1})/d_i\). The real interval is \(0\le x\le1+1/q\) and \(\tau_i\) is at \(x=4\). This is only a nominal turning point after rounding. On the longer interval starting at \(-1/2\) and ending just beyond \(1+1/q\),
\[
 F_i(x)=D_i^2/(m_i^2d_i)
   =(-W'(r_-))(4-x)(1+O(h))+O((m_i d_i)^{-1}).
\]
This follows from the integral mean value formula, also on a thin fixed complex rectangle around the interval. The error is uniformly small since \(m_i d_i\gtrsim M n_i^{p-2}\), with constants allowed to depend on \(h,p\). Thus \(f_i=\sqrt{F_i}\) has a holomorphic branch bounded away from zero with bounded derivative on a slightly smaller rectangle and positive real values on the real axis.

Put \(N=m_i d_i^{3/2}\gtrsim M n_i^{p-3}\) and \(y=(A_i'/A_i)/(m_i\sqrt{d_i})\). Primes on \(A_i,w\) still mean \(r\)-derivatives. At \(x=-1/2\) take \(A_i=1\) and \(\partial_x A_i=N f_i(-1/2)\), so \(y=f_i\) there. Writing \(C=w'/w\) evaluated at \(r\), the Riccati equation for \(e=y-f_i\) is
\[
 e_x=-2N f_i e-N e^2-d_i C(e+f_i)-(f_i)_x .
\]
\par
Join \(-1/2\) by a straight segment to any point \(x\) of a sufficiently thin complex neighbourhood of the working interval. If the segment is parametrised by \(x(\rho)=-1/2+\rho z\) with \(0\le\rho\le1\), then \(\Re(z f_i(x(\rho)))\ge c>0\) and \(|z|\le C_0\) uniformly. Variation of constants bounds the error on any initial subsegment by
\[
 \sup |e|\le C_1\big((\sup |e|)^2+(1+\sup |e|)/N\big),
\]
since the damping kernel is bounded by \(\exp[-2cN(\rho-\rho')]\). Starting at zero, a first crossing of \(3C_1/N\) is impossible for large \(N\). The linear second order equation is analytic throughout the rectangle. Any zero of its solution on one of these segments would cause a pole of its logarithmic derivative, excluded by this bound. This proves the claimed holomorphic bounds, positivity and slope estimate, up to arbitrary positive rescaling.
\end{proof}

\subsection{Comparison, matching and correction}
On \(I_j\), \(j\ge1\), set \(x=(r_j-r)/d_j\). With \(0\le x\le1\),
\[
 \frac{D_{j+1}^2}{D_j^2}
 \le\beta^2\frac{3q-1+x}{3+x}\,(1+O(h))+O_{h,p}(M^{-1})
 \le .8748(1+O(h))+O_{h,p}(M^{-1}).
\]
Indeed \(\tau_{j+1}-r=(3q-1+x)d_j\) and \(\tau_j-r=(3+x)d_j\). The quotient of those lengths increases with \(x\) and is at most \(3q/4\), so its product with \(\beta^2\) is at most \(0.8748\). The additive error uses the uniform lower bound for \(m_i d_i\). Choose \(h\) small and then \(M\) large so this is below \(.90\). Lemma~\ref{ode} gives a positive gap of order \(M n_j^{p-1}\) between the two logarithmic slopes, both of that order. On \(I_0\) the exact logarithmic slope of \(A_0\) is at least \(cM\), whereas that of \(A_1\) is at most \(CM\sqrt{(1-q)h}\). This also gives a strict gap by decreasing \(h\) first. Constants in lower bounds may depend on the final \(h,p\).

Match the two amplitudes at each midpoint, starting with \eqref{hopfmode}. Integrating the gap over a fixed fraction of \(d_j\) gives a weak-to-dominant ratio at most
\[
 \e^{-cM n_j^{p-3}}
\]
on the appropriate quarters, just as in \eqref{ratio}. For an explicit recurrence let \(b_j\) be the midpoint and \(L_j=M n_j^{p-3}\). Then
\[
 A_{j+1}(r_{j+1})\le A_{j+1}(b_j)=A_j(b_j)
 \le A_j(r_j)\e^{-c L_j}.
\]
Both amplitudes on \(I_j\) are bounded by \(A_j(r_j)\), since the ratio at the outer endpoint favours \(j\). Using \(L_j/L_{j-1}=q^{-(p-3)/2}\) bounds both by \(C\e^{-c'M n_j^{p-3}}\) on \(I_j\) for \(j\ge1\). On \(I_0\) absolute decay is unnecessary for the wave, only the small ratio for the correction. Use the same cutoff with a \(G^\sigma\) step. Such steps follow by integrating and normalising a bump built from \(\exp(-x^{-1/(\sigma-1)})\) for \(x>0\), extended by zero.

\subhead{Testing the two columns at the closest approach}
For clarity, the small correction is controlled relative to the \emph{actual} leading columns, even as the two angular directions approach one another. Let \(R=A_w/A_d,\ \gamma_i=A_i'/A_i,\ \phi=\psi_w-\psi_d\). Removing the dominant phase after taking the gradient gives
\[
 p=\binom{\gamma_d}{\ii k_d}+\e^{\ii\phi}R\binom{\zeta'+\zeta\gamma_w}{\ii\zeta k_w},\qquad
 q=-\ii\e^{\ii\phi}(E/A_d)\binom{0}{\ell}.
\]
Here \(E/A_d=-R[2\zeta'\gamma_w+\zeta''+(w'/w)\zeta']\). In particular no inverse of a tiny absolute amplitude survives. Adjacent angular vectors are nonparallel. Their determinants for \(j\ge1\) are \(m_j-m_{j+1}\) and for the first pair the determinant is \(M\). In the ordered dominant and weak basis take \(\ell=(-k_{d2},k_{d1})/\det(k_d,k_w)\). It is uniformly bounded because for \(j\ge1\) the gap is at least \((\beta-1)M\beta^j-1\). Use the two-wave construction with \(b=\sin r,\ c=\cos r\). After normalising the two columns as in Theorem~\ref{pair}, the leading columns are \(e_r,(0,1,k_{d2}/k_{d1})^T\). The second angular ratio is uniformly bounded. All matrices required for inversion have uniformly bounded inverses at zero weak amplitude, since \(B_0\) is uniformly positive on this chart. The exponential comparison gives the same property on each transition. More explicitly, column scaling by \(D=\diag(1/\gamma_d,1/k_{d1})\) changes \(L\) to \(D^TLD\) and multiplies both determinants in the Schur ratio by \((\det D)^2\). The leading scaled \(T\) has determinant one and bounded entries, so the claimed lower bounds are independent of the strip. The extension at the boundary of each strip is exact because \(E\) vanishes with all derivatives there, and \(B=B_0\) at zero flux. At comparable amplitudes both cutoffs are constant and the unaltered sum already solves the equation. No matrix completion is used there.

For \(r\ge r_0\) continue the pure mode \eqref{hopfmode} to \(\pi/4\). Reflect the entire corrected side by \((r,\theta,z)\mapsto(\pi/2-r,z,\theta)\). The round metric and the mode agree through the centre on an open overlap by symmetry. The wave extends by zero and the metric by the round one across both outer edges. The symplectic integral \eqref{area} is strictly positive by angular orthogonality also on the reflected side. The two real energies are constant. For energy, angular orthogonality alone would not justify dropping a variable coefficient. First reduce the correction to the prescribed flux. The extra integrand for a real part is \(w\Re\nabla U\cdot\Re J\). Its sum-frequency term integrates to zero because all angular components are positive, and its difference-frequency term is \(w\Re(\nabla\overline U\cdot J)/2=-w\zeta A_w E/2\). The imaginary part gives the same integral. The remaining static contributions are constant by angular integration.

\clearpage
\subsection{Uniform smoothness and the Gevrey claim}\label{sec:gevrey}
We include the derivative argument because termwise real analyticity on the open strips does not establish regularity at their accumulating ends. Here \(G^s\) means bounds \(C A^l(l!)^s\) for derivatives of total order \(l\) in analytic charts, locally and uniformly over a period. Constants for the normalised wave may depend on \(M\).

On \(I_j\) complexify \(r,\theta,z,t\) within radii \(\epsilon_0 n_j^{-3}\) for small fixed \(\epsilon_0\). The radial radius fits the discs of Lemma~\ref{ode}. Integrating the logarithmic derivative shows that amplitude ratios and their reciprocals change from their real values by factors bounded above by \(\exp(C\epsilon_0 M n_j^{p-3})\). Here and below a bound on a ratio refers to the modulus relative to its value at the real centre. The same exponential cost holds for each oscillatory exponential with either sign, since all frequencies are \(O(M n_j^p)\). For \(I_0\) use the explicit nonvanishing formula on a small neighbourhood of its own interval.

For the corrected metric use \(\Re,\Im\) only on the real slice, then extend the resulting sine and cosine formulas holomorphically. After rotating out the dominant phase, its columns contain no fast trigonometric functions. Let \(X_0,X_1,X_2\) stand for the step and its first two unit-argument derivatives as independent variables in fixed bounded complex neighbourhoods. One must check that the completion remains usable for these artificial jets. Before real column splitting the angular part of the rotated gradient and the flux have the form
\[
 p_{\rm ang}=\ii k_d+\ii X_0 R\,\e^{\ii\phi}k_w,\qquad
 q_{\rm ang}=-\ii F\,\e^{\ii\phi}\ell,
\]
where \(R=A_w/A_d,\ \phi=\psi_w-\psi_d,\ F=E/A_d\) with the substituted jets. For all real jets \(\overline p\cdot q=-X_0 R F\) is real since the flux has no radial component. Thus the split identity \(P^TQ=Q^TP\) persists by analytic continuation in the independent variables, without complex conjugating any complexified coordinate. No holomorphic extension of a Gevrey cutoff is required. \par The radial derivatives on the actual strip cost at most powers of \(d_j^{-1}\). Every term of the weak column and flux contains the weak amplitude ratio, times a fixed number of trigonometric factors and quantities of polynomial size in \(M,n_j\). For sufficiently small \(\epsilon_0\) these terms remain exponentially small. The leading column normalisation uses the holomorphic nonzero slopes in Lemma~\ref{ode}. Consequently the denominators in \eqref{schur} stay separated from zero. The change \(B-B_0\), and hence \(h_M-h_{\rd}\), remains exponentially small on these complex domains since it vanishes at zero flux.

Rescale the four variables by \(n_j^{-3}\). In these variables the analytic functions have fixed smaller radii and the real step jets are uniformly \(G^\sigma\) because \(n_j^{-3}/d_j\) is bounded. Cauchy estimates followed by composition give, in the original coordinates,
\begin{equation}\label{gev}
 |\partial^\alpha(h_M-h_{\rd})|
 \le C\e^{-cM n_j^{p-3}} C_1^{l} n_j^{3l}(l!)^\sigma,\qquad l=|\alpha|.
\end{equation}
For clarity, Taylor coefficients of an analytic outer map are bounded by its supremum times a geometric factor in the degree. In the coefficient of order \(l\) of a composition the inner derivatives divided by factorials contribute at most \(C^l\prod_i(l_i!)^{\sigma-1}\le C^l(l!)^{\sigma-1}\) for \(\sum l_i=l\). The ordered positive partitions and choices of the fixed number of components cost at most another exponential. Multiplying back by \(l!\) gives \eqref{gev}. Here the coefficient argument uses finite jets, not convergence of the Taylor series of the real step. Each shifted jet is \(G^\sigma\) since \(((l+2)!)^\sigma\le C^{l+1}(l!)^\sigma\). The wave itself has the same bound on \(j\ge1\), using the absolute decay instead of the ratio. Its remaining central portion is Gevrey for each fixed \(M\).

Optimising \(x^{3l}\e^{-c M x^{p-3}/2}\) over \(x\ge1\) costs at most \(C_2^l(l!)^{3/(p-3)}\) for \(M\ge1\). The unused exponential gives flatness at the two accumulating ends and convergence to the round metric in every smooth norm. Our choice \(\sigma+3/(p-3)<s\) proves the stated regularity. Neither the estimates nor the construction produce the analytic endpoint \(s=1\).

\clearpage
\subsection{Causality, field statistics and the source}
Uniform equivalence of the spatial metrics to the round metric proves the Cauchy assertion exactly as in Section~\ref{sec:close}. A comoving laboratory point is a complete geodesic parametrised by proper time \(t\). Join this point to the spatial location of any event by a smooth path \(\alpha:[0,1]\to S^3\). Evaluate it at \(s\eta(t)\), with \(0\le s\le1\) and a broad bump \(\eta\) equal to one at the event time. The speed bound is uniform and the endpoints are fixed. This proves the envelope claim. We do not infer affine completeness of every geodesic from bounded metric components.

Both confined solutions vanish on \(X_c\), so the Weyl and oscillator proofs apply verbatim, choosing a spatial open neighbourhood of their support that may extend slightly into the exterior. Only vanishing of the waves on \(X_c\) is used for commutation. If a disjoint open decoder region is desired, first enlarge the excluded band slightly. A pure quasifree Hadamard state exists also on the compact slice. In the massless case one can choose positive Gaussian Cauchy covariance for the single static zero mode in an auxiliary past, or deform from a strictly positive auxiliary mass. No zero-frequency ground state is assumed.

In the static limit the Einstein tensor has \(G_{00}=3,\ G_{0i}=0,\ G_{ij}=-(h_{\rd})_{ij}\). For two nonzero future causal vectors normalised to unit time component the contraction is bounded below by \(3-1=2\). This strict margin and compactness in space imply the same strict sign for the nearby metrics uniformly in time. Indeed their normalised cones vary continuously and their Einstein tensors converge uniformly by \eqref{gev} through order two. Positivity on all such pairs is the strict dominant energy condition. Conservation follows from the contracted Bianchi identity. This completes Theorem~\ref{round}.\hfill\(\square\)

\topic{A useful control experiment}
For the unperturbed static metric every all-time laboratory generates the global algebra in continuous quasifree representations by \cite{St}. For the convergent sequence just constructed the exterior misses a full oscillator. The high angular and temporal frequencies in the changing solutions matter. Nothing here gives a nonzero limiting confined solution. The band can be narrow but its angular extent is global. Its fraction of the round volume equals \(\cos(2r_-)\), obtained by integrating \(w\). For the original choice this is about \(70.7\%\). There are also trapped rays. For instance a great circle in the central Clifford torus given by equal angular speeds remains in the unchanged round patch. There is no Euclidean end on which to apply Proposition~\ref{pm}.

\topic{A stability test within the energy condition}
Apply the heat-kernel average of Proposition~\ref{analytic} to the spatial metric of one sufficiently late member. The exact round region remains fixed. For sufficiently small averaging parameter the strict energy inequality persists by the same uniform second-order margin. Yet unique continuation restores the global algebra to any all-time laboratory in a continuous quasifree representation. Both behaviours therefore occur with strict dominant energy, arbitrarily close in the smooth topology. This says nothing about whether the averaged metrics solve one fixed matter model.

\clearpage
\chap{Classical backreaction}{A matter model for two opposite waves}\label{sec:source}
A conserved effective tensor satisfying an inequality does not by itself specify dynamical matter. Here a classical inverse construction is possible for the closed examples. The couplings will depend on the chosen solution. Let \(\kappa=8\pi G_N\), and use the unit round radius as length unit.

\begin{prop}[Two solutions of one engineered system]\label{engineer}
Fix a sufficiently late member \(g\) of Theorem~\ref{round} and any nonzero confined real mode \(u\). For all sufficiently small \(a>0\) one can choose a positive Riemannian target metric for four wave-map degrees of freedom and a positive constant potential such that
\[
 (g,X,\phi)=(g,\id,+au),\qquad (g,X,\phi)=(g,\id,-au)
\]
both solve the classical Einstein--wave-map--Klein--Gordon equations with the same couplings for all \(t\). The complete metric and all exterior matter data agree. The effective total stress obeys strict dominant energy.
\end{prop}
\begin{proof}
Use a target copy \(N=\R\times S^3\), letting \(X\) be a map into it. Write \(V_0=1/\kappa\), \(U(\phi)=\mu^2\phi^2/2\). For a positive target metric \(D\) the matter Lagrangian density divided by the spacetime volume is
\[
 \tfrac12\tr_g X^*D - V_0
 +\tfrac12\tr_g(\dd\phi\otimes\dd\phi)-U(\phi) .
\]
The stress in our convention is \(A-\tfrac12(\tr_g A)g+(V_0+U)g\), where \(A=X^*D+\dd\phi\otimes\dd\phi\). Trace reversal makes Einstein's equation
\[
 \Ric/\kappa=X^*D+\dd\phi\otimes\dd\phi-(V_0+U)g .
\]
Prescribe as a tensor on the target, through the fixed identification,
\begin{equation}\label{target}
 D=\Ric_g/\kappa+(V_0+U(au))g-a^2\dd u\otimes\dd u .
\end{equation}
At \(g_0,\ a=0\) the formula is \((\dd t^2+h_{\rd})/\kappa\). The \(a=0\) expression thus remains uniformly positive for late members. For one fixed member uniform boundedness of \(u,\dd u\) over all time follows from periodicity and compactness. Choosing \(a\) small preserves positivity. From now on \(D\) is held fixed in the action, including under variation of \(g\).

The trace-reversed equation holds for the identity map and either sign by construction. The Klein--Gordon equation holds and its stress is separately conserved. Thus the wave-map stress is conserved by Bianchi. Differentiating that stress gives \(\nabla^a T^X_{ab}=D(\tau_g X,\partial_b X)\), with \(\tau_g X\) the covariant wave-map tension. The constant potential has zero derivative. Since \(\dd X\) is invertible and \(D\) is positive, \(\tau_g X=0\). This proves the remaining matter equation, with identical \(D\) for both signs.
\end{proof}

\topic{Interpretation}
The target is specified point by point from the desired geometry and squared signal. All kinetic terms are positive in target space. A freely chosen material need not realise it. The two classical solutions differ inside, carry the same stress everywhere and can be distinguished by a sign-sensitive coupling. They do not constitute a derivation of the quantum memory with dynamical gravity. In particular a code-independent mean stress does not settle stress fluctuations, the response to measurement, semiclassical self-consistency or nonlinear stability.

\clearpage
\chap{Energy on the sphere}{The energy price near the round sphere}\label{sec:price}
There is a quantitative difference between the Euclidean end and a closed spatial universe. Round harmonics can concentrate away from a fixed open set with exponentially small tails. We can compare a hidden solution to a round solution over one fixed, sufficiently long observation interval. No uniform bound on the derivatives of the perturbed metric is needed for this comparison.

Fix the band \(K_c\) in Theorem~\ref{round}, a nonempty open ball \(U\) in its complement and a mass \(\mu\). Measure metric error in the round frame. For \(0<\epsilon<1/2\) take the infimum
\begin{equation}\label{price}
 {\cal P}(\epsilon)=\inf\left\{ {\cal E}_*(u)+{\cal E}_*(v)\right\}
\end{equation}
over smooth synchronous metrics on \(\R\times S^3\) with \(\sup_{t,x}|h_t-h_{\rd}|_{\op}\le\epsilon\) and smooth real Klein--Gordon pairs vanishing on \(\R\times U\), with \(\Omega(u,v)=1\). As in Proposition~\ref{cost}, \({\cal E}_*\) is the supremum of the classical slice energy. Empty infima are infinite.

\begin{thm}[Proposed matching bounds]\label{sharp}
There are positive constants depending on \(\mu,U\) such that, for all sufficiently small \(\epsilon>0\),
\[
 c\log(1/\epsilon)\ \le\ {\cal P}(\epsilon)\ \le\ C\log(1/\epsilon).
\]
The upper bound permits the additional requirements of strict dominant energy, periodicity and vanishing on the entire exterior \(X_c\) of the fixed band. The lower bound needs only the one observed ball.
\end{thm}

\subsection{Two estimates on the static background}
Let \(\Pi_l\) be the round harmonic projector of degree \(l\), with \(-\Delta_{\rd}\) eigenvalue \(l(l+2)\). These harmonics are restrictions of homogeneous harmonic polynomials in four Euclidean variables. This follows by the polar Laplacian formula and completeness by harmonic decomposition of polynomials and polynomial density on the sphere.

\topic{A spatial estimate}
For any member \(Y_l\) of one eigenspace,
\begin{equation}\label{restriction}
 \|Y_l\|_{L^2(S^3)}\le C\e^{C l}\|Y_l\|_{L^2(U)} .
\end{equation}
Here is an elementary estimate uniform over the degeneracy. Take a ball \(B\) with closure inside \(U\), of radius less than \(\pi/4\). Join its centre and a point of global maximum modulus by a great circle. The restriction is a trigonometric polynomial of degree at most \(l\). Multiplying by \(\e^{\ii l t}\) gives a polynomial in \(\e^{\ii t}\) of degree at most \(2l\). For \(l\ge1\) interpolate at \(2l+1\) equispaced parameters on a fixed arc inside \(B\). The denominator at node \(j\) in the Lagrange formula has modulus at least
\[
 (c_B/l)^{2l}j!(2l-j)!
\]
by the chord bound. The numerator is at most \(2^{2l}\). Summing the resulting bounds and using \((2l)!\ge(2l/\e)^{2l}\) costs at most \(C_B^l\). Thus at some node \(|Y_l|\ge C_B^{-l}\|Y_l\|_\infty\).

On any great circle every Fourier coefficient has modulus at most \(\|Y_l\|_\infty\), giving the slope bound \(l(l+1)\|Y_l\|_\infty\). On a ball of radius \(c C_B^{-l}/(l+1)^2\) about that node, inside \(U\), at least half the lower amplitude remains. Round ball volume is bounded below by a constant times the radius cubed. This proves \eqref{restriction} on enlarging \(C\). Constants handle \(l=0\).

\topic{A time estimate}
Write the round wave as
\[
 v(t)=\sum_{\omega_l>0}\left(A_l\e^{\ii\omega_l t}+B_l\e^{-\ii\omega_l t}\right)
   +Z(t),\qquad \omega_l=\sqrt{l(l+2)+\mu^2}.
\]
Here \(A_l,B_l\) are degree-\(l\) harmonics. The extra term \(Z\) is zero except when \(\mu=0\), in which case \(Z=A_0+tB_0\) consists of spatial constants. For some fixed \(T\) one has
\begin{equation}\label{timebound}
 \sum_l\big(\|A_l\|_{L^2(U)}^2+\|B_l\|_{L^2(U)}^2\big)
 \le C_T\int_{-T}^T\|v(t)\|_{L^2(U)}^2\,\dd t .
\end{equation}
We give the Ingham-type argument to handle the zero mode. The ordered distinct oscillatory frequencies, including their negatives and adjoining 0 in the massless case, have a uniform gap \(\gamma_\mu>0\). The positive spacings tend to one and the finitely many remaining gaps are positive. Choose a nonnegative even smooth bump \(\chi\) supported in \((-1,1)\) with integral one. Test the squared norm against \(T^{-1}\chi(t/T)\). The scalar exponentials have unit diagonal Gram entries. Off-diagonal entries are bounded by \(C(1+T|\omega-\omega'|)^{-2}\) by twice integrating by parts. The row sums of off-diagonal moduli are \(O((T\gamma_\mu)^{-2})\).

For zero frequency use the two scalar functions \(1\) and \(t/T\), rescaling the second to unit weighted norm. They are orthogonal by evenness. Cross entries use the transforms of \(\chi(s)\) and \(s\chi(s)\), with the same decay and a fixed multiplicity factor. For sufficiently large \(T\) the off-diagonal row sums are less than \(1/2\), so the Gram lower bound follows from \(2|\langle a,b\rangle|\le\|a\|^2+\|b\|^2\) for coefficient vectors in \(L^2(U)\). This controls \(T B_0\) up to a constant when present. Smooth data allow the finite sums to pass to the limit. This proves \eqref{timebound}.

\subsection{The lower bound for arbitrary admissible metrics}
At an arbitrary time, translated to zero, give the round wave \(v\) the same position and velocity as the hidden wave \(u\). Write \(w=\dd\vol_{h_t}/\dd\vol_{\rd}\) and use round gradients and divergences. As in Proposition~\ref{cost},
\[
 (\partial_t^2-\Delta_{\rd}+\mu^2)(u-v)
 =\partial_t[(1-w)u_t]+\Div_{\rd}[(w h^{-1}h_{\rd}-I)\nabla_{\rd}u]+\mu^2(1-w)u .
\]
Each source before differentiation has norm at most \(C_\mu\epsilon\sqrt{{\cal E}_*(u)}\) in round spatial \(L^2\). The scalar mass term vanishes for \(\mu=0\). The free operators \(\cos(t\omega)\) and \(\sin(t\omega)/\omega\) have norms at most 1 and \(|t|\), with the latter defined by continuity on constants. The composition of the sine propagator with divergence has norm at most one by duality and the bound \(\|\nabla_{\rd}(\sin(t\omega)/\omega)\|\le1\). Integrating the time derivative by parts costs one endpoint term of size at most \(C T\epsilon\sqrt{{\cal E}_*}\) and a cosine integral. Duhamel forward and backward gives
\[
 \sup_{|t|\le T}\|u(t)-v(t)\|_{L^2(S^3)}\le C_T\epsilon\sqrt{{\cal E}_*(u)} .
\]
All constants are independent of the chosen origin of time.

Since \(u\) vanishes on \(U\), apply \eqref{timebound} to \(v\), then \eqref{restriction} to the low modes of \(v(0)=u(0)\). The high modes are controlled by the gradient. For \(N\ge1\),
\[
 \|u(0)\|_{L^2(S^3)}
 \le C\big(\e^{CN}\epsilon+(N+1)^{-1}\big)\sqrt{{\cal E}_*(u)}.
\]
Indeed the low norm squares add by orthogonality on the whole sphere, and the eigenvalues above \(N\) are at least \((N+1)^2\). Choose \(N=\lfloor\log(1/\epsilon)/(2C)\rfloor\) with \(C\) the exponential constant. Uniformly at every time,
\[
 \|u(t)\|_{L^2(S^3)}\le\frac{C'}{\log(1/\epsilon)}\sqrt{{\cal E}_*(u)} .
\]
Use this for both members of an admissible pair in the symplectic integral, bounding their time derivatives by energy. Normalisation gives the lower inequality of Theorem~\ref{sharp}.

\clearpage
\subsection{The matching upper bound}
Take the pair of Theorem~\ref{round} before normalising. Integrate the complex equation against \(\overline U\) over one period. The periodic boundary terms cancel. The mean kinetic integral equals the mean gradient-plus-mass integral. By the energy check the sum of the energies is constant, and angular orthogonality computes the kinetic integral at every time. Dividing by \eqref{area}, the sum of energies \emph{after} normalisation is exactly
\begin{equation}\label{exactE}
 \frac{\int w(r)\sum_i \lambda_i^2 a_i(r)^2\,\dd r}
      {\int w(r)\sum_i \lambda_i a_i(r)^2\,\dd r}.
\end{equation}
The amplitudes here are those of the unnormalised complex wave. On \(I_0\) both are at most one. On \(I_j\), \(j\ge1\), their absolute bound is \(C\e^{-cM n_j^{p-3}}\), whereas the squared frequencies grow at most like \(C M^2 n_j^{2p}\). The same holds by reflection. Thus all terms with \(i\ge1\) in the numerator cost at most \(CM^2\). Uniform summability follows from the geometric growth of \(n_j\). The corresponding denominator terms cost at most \(CM\).

On a fixed central interval \(w(r)/w(r_0)\ge1+\delta\) for some \(\delta>0\). Hence the central contribution to the denominator is at least \(cM(1+\delta)^{2M}\). The quotient in \eqref{exactE} equals \(\lambda_0+O(\e^{-c'M})=O(M)\). Now \eqref{gev} gives a metric error at most \(C_0\e^{-c_0M}\). Choose the least integer above \(c_0^{-1}\log(C_0/\epsilon)\) beyond the fixed admissibility thresholds. This yields the upper bound.\hfill\(\square\)

\topic{What has been optimised}
The lower estimate applies to every admissible pair. The upper estimate chooses both the metric and the pair. For the specific degree-two qubit code the difference in mean energy in Proposition~\ref{numberenergy} is three times the price of its pair. The theorem does not assign a universal energy cost to all ways of hiding quantum information, or price the matter maintaining the background. The matching estimate is specific to the closed geometry.

\topic{Finite temporal resolution}
For this sequence even the lowest temporal frequency of the constructed modes is of order \(M\), since all \(\lambda_i\ge cM\). More concretely, let \(u\) be either normalised member of the pair and \(f\) a fixed smooth compact spacetime test. Each term in the real field is a smooth spatial profile times a sine or cosine with that lower frequency bound. The volume is independent of time. Integrating \(l\) times in time and using spatial Cauchy--Schwarz gives
\[
 \left|\int f u\,\dd\vol_{g_M}\right|\le C_{f,l}M^{-l-1/2}.
\]
Indeed the \(l\)-fold temporal primitive obtained by dividing each complex mode by \((\ii\lambda_i)^l\) has squared spatial norm bounded by \(C M^{-2l-1}\), by angular orthogonality and the normalisation \eqref{area}. There are no temporal boundary terms. Thus a fixed linear test becomes insensitive faster than every inverse power, even though tests built from the modes recover the oscillator exactly. The estimate concerns these linear signals. It is not a bound for unrestricted measurements in a fixed region.

\clearpage
\chap{Expanding backgrounds}{How much survives cosmic expansion?}\label{sec:cosmos}
The static result suggests three separate questions. Can the background expand without losing unlimited two-way access? Can it follow a radiation, matter and cosmological-constant expansion history throughout its lifetime? Can we dispense with the closed spatial geometry? The answers below have different observation regions. They are proposed extensions for independent review. No observed wave or material source is inferred.

Use conformal time \(\eta\) and put
\[
 g=A(\eta)^2(\dd\eta^2-h(\eta,x)),\qquad
 {\cal H}=A'/A,\quad A>0 .
\]
Primes on time functions in this section denote conformal derivatives. We use both the unit round and the flat comoving reference metric \(h_0\), with spatial curvature \(K=1,0\) respectively. The aim is to prescribe an expansion history and allow a small smooth change of the spatial metric. Exact homogeneity would remove the freedom we use.

\begin{lem}[Temporal replacement]\label{temp}
Suppose \(\sqrt{\det h}=w(x)\) is time independent. Then
\begin{equation}\label{rescale}
 A^3(\Box_g+\mu^2)(A^{-1}U)
 = U_{\eta\eta}-w^{-1}\partial_i(w h^{ij}\partial_j U)+Q U,\qquad
 Q=\mu^2 A^2-A''/A .
\end{equation}
On any compact conformal interval, the two-wave construction of Theorem~\ref{round} works for this equation with a smooth real \(Q(\eta)\). The resulting spatial metrics converge in every fixed smooth norm to \(h_{\rd}\). The same smooth construction works on the whole line when \(Q\) and all its derivatives are bounded and \(Q'\in L^1(\R)\). Time periodicity and the constant energy assertion are dropped.
\end{lem}
\begin{proof}
The time part of the densitised wave operator is \(\partial_\eta(A^2w\partial_\eta)\). Substituting \(U/A\) gives \eqref{rescale}. A naive rescaling of the original static wave leaves a residual \((Q-\mu_{\rm old}^2)U\). To remove it, use the spatial functions of the proof with auxiliary mass zero. Write \(\omega_i\) for the corresponding time frequencies, including \(\omega_0=\sqrt{4M(M+1)}\). Replace each \(\exp(\ii\omega_i\eta)\) by the complex solution
\[
 T_i''+(\omega_i^2+Q)T_i=0,\qquad
 T_i(\eta_*)=1,\quad T_i'(\eta_*)=\ii\omega_i .
\]
Each uncut term now solves the reference equation exactly. Real \(Q\) gives
\[
 \operatorname{Im}(\overline T_i T_i')=\omega_i,\quad
 F_i=|T_i'|^2+(\omega_i^2+Q)|T_i|^2,\quad F_i'=Q'|T_i|^2.
\]
Take \(M\) so large that \(\omega_i^2>2\|Q\|_\infty\) for every \(i\). Gronwall with exponent \(2\|Q'\|_1/\omega_i^2\) gives \(F_i\le C\omega_i^2\). The Wronskian then gives \(c\le |T_i|\le C\). Repeated differentiation of the ODE and reciprocal rule gives polynomial bounds in \(\omega_i\) at each order for \(T_i,T_i^{-1}\).

\clearpage
On each transition divide the gradient and desired flux by \(A_d T_d\e^{\ii k_d\cdot y}\) after spatial differentiation, where \(A_d\) denotes a radial amplitude, not the scale factor. In the proof of Theorem~\ref{round} the relative phase is now
\[
 Z=(T_w/T_d)\exp(\ii(k_w-k_d)\cdot y).
\]
Its modulus need not be one. With \(R=A_w/A_d,\ F=E/A_d\), the angular columns are obtained from \(p_{\rm ang}=\ii k_d+\ii\zeta R Z k_w\) and \(q_{\rm ang}=-\ii F Z\ell\). Their Hermitian pairing is \(-\zeta R F|Z|^2\), still real. Also the desired unrotated flux has divergence \(w E T_w\e^{\ii k_w\cdot y}\) after multiplication by \(w\). The Schur correction therefore works unchanged. Its determinant is exactly the required one, closing the apparent circularity in \eqref{rescale}. Every fixed derivative of the correction costs only a polynomial times the exponentially small ratio. This proves smoothness up to the accumulating edges and convergence, with no need for a Gevrey assumption on \(A\).

The real and imaginary parts of \(U/A\) have conserved pairing
\[
 \int A^2\operatorname{Im}\!\left(\overline{(U/A)}\,\partial_\eta(U/A)\right)w\,\dd r\,\dd^2 y
 =(2\pi)^2\int w\sum_i \omega_i a_i(r)^2\,\dd r>0 .
\]
The term proportional to \(A'\) is real and the other scale factors cancel. This also covers the angle-exchanged reflected half.
\end{proof}

\subsection{A test for the energy condition}
Write \(\kappa=8\pi G_N\). For the unperturbed Friedmann--Lema\^{i}tre--Robertson--Walker (FLRW) reference the total comoving density and pressure obey \cite{Tong}
\begin{equation}\label{DEC}
 \kappa A^2\rho=3({\cal H}^2+K),\qquad
 \kappa A^2p=-(2{\cal H}'+{\cal H}^2+K).
\end{equation}
Thus strict dominant energy with a uniform margin on unit-conformal-time directions follows if
\[
 {\cal H}^2+K-{\cal H}'\ge c>0,\qquad
 2({\cal H}^2+K)+{\cal H}'\ge c>0 .
\]
When \({\cal H},{\cal H}'\) are bounded, this test is open under uniformly small \(C^2\) changes of \(h\) in the reference frame. Indeed, setting \(\bar g=g/A^2,\ f=\log A\), one has
\[
 G[g]=G[\bar g]-2\bar\nabla^2 f+2\,\dd f\otimes\dd f+
 (2\bar\Box f+|\dd f|_{\bar g}^2)\bar g .
\]
Consequently the coordinate tensor changes uniformly little and the normalised cones change continuously. This uses the total source, including vacuum energy if present. For a finite perturbation interval, a separately subtracted cosmological constant is also allowed whenever the remaining reference stress has strict margin there.

\clearpage
\subsection{An eternal expansion with no observer horizon}
\begin{thm}[Matching a finite expansion epoch]\label{epoch}
Take any smooth expanding closed FLRW scale factor on a compact conformal interval, extending smoothly a little beyond it, with \({\cal H}>0\) and strict inequalities in \eqref{DEC} in the sense \(\rho>|p|\). There is a smooth extension to \(\R\) agreeing with it on that interval, static sufficiently far in the past and coasting in proper time sufficiently far in the future. For the minimally coupled massless scalar there are arbitrarily small smooth perturbations of the conformal spatial metric supporting a permanently exterior-invisible symplectic pair with strict dominant energy. Every comoving observer has infinite proper time in both directions and two-way access to every event.
\end{thm}
\begin{proof}
Use \(y=\arctan{\cal H}\). For \(K=1\) the strict inequalities are exactly \(-2<y'<1\). Extend the argument of the given \(y\) by a smooth nondecreasing reparametrisation equal to the identity on the interval, of derivative between zero and one and constant just outside a slightly larger interval. Such a map is obtained by integrating a cutoff on each side. Its image stays in the original enlarged domain. The new \(y\) is constant on both tails and obeys the same inequalities. Farther into the past replace the left constant by a slow smooth rise from zero to that constant, with derivative below one. This construction keeps \(0\le y<\pi/2\) and a uniform strict margin. Integrate \(A'/A=\tan y\) with the prescribed normalisation.

Now \(Q=-{\cal H}'-{\cal H}^2\) is constant on each tail. Lemma~\ref{temp} and the preceding energy test apply. The spatial metric perturbation can be made small uniformly with every fixed derivative in the conformal frame. Its exterior is exactly the chosen FLRW background. Since \(A\) is bounded below, \(\int A\,\dd\eta\) diverges on both ends. In the future \(A'=bA\) for constant \(b>0\), which means \(\dd A/\dd t=b\) in proper time. The conformal factor leaves the slow-path argument of Theorem~\ref{round} intact. The oscillator conclusion follows from Theorem~\ref{memory}.
\end{proof}

\topic{A classical source for the two signs}
The inverse construction in Proposition~\ref{engineer} also works here. In target coordinates let \(V(X)=(\rho-p)(X^0)/2\) from the reference history. For a massless physical wave \(u\) use the fixed target
\[
 D=\Ric_g/\kappa+Vg-b_0^2\dd u\otimes\dd u .
\]
At the reference metric and \(b_0=0\) this equals \(A^2(\rho+p)(\dd\eta^2+h_{\rd})/2\), uniformly positive. The conformal Ricci formula gives uniform continuity as above, and \(A^2V\) is bounded. The mode and its first derivatives are bounded for each fixed construction by Lemma~\ref{temp} and \(A\ge c>0\). Thus small \(b_0\) preserves positivity. Conservation gives \(D(\tau_gX+\operatorname{grad}_D V,\partial_bX)=0\), the map equation with potential. This model is tailored to the chosen history and field. It does not derive standard cosmological matter from the scalar.

\clearpage
\subsection{Keeping radiation, matter and a cosmological constant}\label{sec:history}
Consider a closed reference universe with scale factor \(x\) normalised to one today, \(H_0\) today's Hubble parameter and curvature parameter \(\Omega_K=-k<0\). Let \(A=x/(H_0\sqrt{k})\) in units \(c=1\), and set
\begin{equation}\label{lcdm}
 P(x)=\Omega_r+\Omega_m x-kx^2+\Omega_\Lambda x^4,\qquad
 \eta(x)=\sqrt{k}\int_0^x\frac{\dd y}{\sqrt{P(y)}} .
\end{equation}
Assume the three density parameters are positive, \(P(1)=1\) and \(P>0\) for \(x\ge0\). This is the expanding Friedmann branch for radiation, pressureless matter and vacuum energy \cite{Tong}. Its conformal lifetime \(T=\eta(\infty)\) is finite, by the constant and quartic terms. Its future proper duration is infinite. The past terminates at the big bang. The nonvacuum density and pressure satisfy strict dominant energy on each compact subinterval. A positive cosmological constant also leaves strict total dominant energy at every finite regular event, though the margin can shrink to zero. A uniform small-perturbation argument over the whole open interval would be unjustified.

\begin{thm}[Full conformal lifetime with a finite switching interval]\label{lifetime}
For every history \eqref{lcdm} and fixed physical mass \(\mu\ge0\), smooth perturbations supported in a compact spacetime region of the regular universe can be chosen arbitrarily small in every fixed smooth norm. They obey strict dominant energy and admit a normalised pair invisible to the whole joint exterior of a fixed comoving band throughout \(0<\eta<T\). The joint exterior's timelike envelope contains a neighbourhood of a complete Cauchy slice. Hence its scalar algebra misses a quantum oscillator even though its envelope generates the global algebra. These statements do not require a single observer to reach the whole universe.
\end{thm}
\begin{proof}
Set \(\delta=\min(T/100,\pi/200)\). Use Theorem~\ref{round} with half-width \(5\delta\), i.e. \(r_-=\pi/4-5\delta\). Apply Lemma~\ref{temp} on \([\delta,T-\delta]\). Choose a smooth time cutoff supported inside this interval, equal to one on \([2\delta,T-2\delta]\). Multiply \(h-h_{\rd}\) by this cutoff. The scale factor stays unchanged. Positivity holds, and each metric derivative tends uniformly to the reference value on the compact support. Strict dominant energy follows there for large \(M\), including after subtraction of the specified vacuum stress. Outside the support one has the reference exactly.

\emph{Continue the solutions by Cauchy evolution.} A time cutoff on the waves would create a source. The metric cutoff too changes the volume term, so use the exact middle solutions only on the middle interval and take their data into the full modified equation on both tails. On every compact subinterval the Cauchy problem is well posed. Uniqueness gives compatible solutions on the entire open lifetime. Pairing is conserved. For large \(M\) all causal spatial speeds in the round norm are at most two. Each tail lasts \(2\delta\), so finite propagation confines both waves within half-width \(9\delta\). Take the excluded band to have half-width \(10\delta\). The extra gap permits the decoder to have support disjoint from the exterior.

For any point in the band, a radial path of round length at most \(11\delta\) from an exterior station reaches it. For points sufficiently near \(\eta=T/2\) there is more than \(40\delta\) on each side. A smooth out-and-back radial excursion with speed below \(1/2\) fits there. Such speeds are strictly timelike for \(h\le2h_{\rd}\). Shrinking the radial excursion gives the endpoint-preserving homotopy. The entire middle slice and a time neighbourhood are thus covered, including the exterior itself. The time-slice property \cite{BGP} gives the global algebra in the envelope, and the conserved pair gives the obstruction by Theorem~\ref{memory}.
\end{proof}

\clearpage
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.5cm,y=1cm,>=stealth,font=\small]
\fill[pale] (-2.5,0) rectangle (2.5,4);
\fill[teal!40](-2.2,0)--(-1.25,.68)--(-1.25,3.32)--(-2.2,4)--(2.2,4)--(1.25,3.32)--(1.25,.68)--(2.2,0)--cycle;
\draw[slate,dashed] (-2.5,0)--(-2.5,4) (2.5,0)--(2.5,4);
\foreach \y/\lab in {0/0,.68/{2\delta},3.32/{T-2\delta},4/T}
 \draw[slate] (-3.15,\y) node[left]{\(\lab\)}--(3.2,\y);
\draw[ink,thick] (-2.87,.32)--(-2.87,3.68);
\draw[rust,thick](-2.87,.81).. controls (-1.9,1.18) and (0,1.52)..(0,2)..controls (0,2.48) and (-1.9,2.82)..(-2.87,3.19);
\fill[rust] (0,2) circle(1.9pt);
\node at (.49,2) {Visit};
\node at (0,3.02) {Confined pair};
\node at (0,.29) {Cauchy evolution};
\node at (0,3.7) {Cauchy evolution};
\node[rotate=90] at (2.87,2){Exterior};
\end{tikzpicture}
\caption{Comoving radial section, with the short tails enlarged. Dark shading bounds possible support. The dashed lines delimit the excluded band. The return is an interior measurement protocol. The whole exterior alone misses the pair.}
\end{figure}

\topic{A scale check}
For illustration take \((\Omega_r,\Omega_m,k,\Omega_\Lambda)=(0.00009,0.315,0.001,0.68591)\). Equation~\eqref{lcdm} gives \(T\simeq0.13695\), with today at \(0.73464 T\). The example is illustrative, not a fit. The Planck 2018 joint BAO constraint was consistent with zero spatial curvature \cite{Planck}. At \(H_0=67.4\) km/s/Mpc the excluded half-width \(T/10\) is about \(1.93\) Gpc today. The angular directions extend around the universe. A smaller \(\delta\) is allowed, with the collar and frequency thresholds chosen anew. No bound on a realistic preparation cost is claimed.

\topic{A trip centred on the illustrative present}
The shorter conformal time available is \(0.26536T\) into the future. A path from just outside the band to its centre can have length less than \(0.11T\), requiring less than \(0.22T\) at speed \(1/2\) up to arbitrarily small smoothing margins. A departure before the present and a return after it are therefore possible even for a visit to the central mode today. No inference about actually building that apparatus follows.

\topic{Why the two tails matter}
Neither the high-frequency estimate for \(T_i\) nor the minimum energy-condition margin has to be uniform at the singular endpoints. For example, with positive vacuum density and an asymptotically de Sitter future, \(A''/A\) grows like \(2/(T-\eta)^2\). The cutoff restores the exact background before that limit, and the remaining propagation distance is bounded. The proof uses the finite lifetime in conformal time deliberately. It cannot be transplanted to an infinite conformal future by simply removing the buffers.

\clearpage
\subsection{A spatially flat reference on Euclidean space}\label{sec:flatFLRW}
The round construction uses the topology and rays of a closed space. A local variant needs neither. Its observation region is weaker. We make the distinction explicit to avoid claiming invisibility outside an ordinary small ball.

\begin{thm}[A flat FLRW exterior and a nearby readable region]\label{flatHistory}
Take a spatially flat FLRW reference \(A^2(\dd\eta^2-\dd x^2)\) with finite conformal length, rescaling all comoving coordinates so \(0<\eta<1\). Suppose \(A\) is smooth and positive on that interval and the reference has strict dominant energy. This includes the flat radiation, dust and positive vacuum history. For each fixed mass there are arbitrarily small smooth spatial metric perturbations of compact spacetime support, retaining strict dominant energy, for which a nonzero scalar wave with compact Cauchy data vanishes throughout
\[
 X_f=(0,1)\times\big(\{r<0.95,\ |z|<1\}\ \cup\ \{|x|>9\}\big),
 \qquad x=(r\cos\theta,r\sin\theta,z).
\]
There are two pure Hadamard preparations identical on \(X_f\) and perfectly distinguishable in a small region reachable on a return trip from a specified comoving laboratory inside \(X_f\). Any prescribed finite quantum dimension can likewise be decoded there with exact privacy from \(X_f\), under global preparation.
\end{thm}
\begin{proof}
Use the product calculation of Section~\ref{sec:pair} with \(D_0=1\), auxiliary mass zero, and \(z\) a real coordinate. All formulas are local in \(z\). Take the annuli of Section~\ref{sec:ann} with \(h_{J_0}<.01\) and \(\kappa_j=\sqrt{\lambda_j^2-1}\), using the effective mass one in the Bessel argument. On the compact interval \([.005,.995]\) replace each time factor by \(T_j\) of Lemma~\ref{temp} with \(\eta_*=1/2,\ \omega_j=\lambda_j\). The lower barrier and weak ratios are unaffected. Every fixed derivative still has a polynomial cost against exponential suppression. Use the same nonparallel vectors \((m_j,1)\) to complete both quadratures.

Omit the bridge. For \(r\ge r_{J_0}\) continue the pure Bessel wave in the Euclidean product metric with the same time factor. Its later zeros present no denominator, since no correction is needed there. Extend by zero for \(r\le1\). This defines an auxiliary solution on the whole spatial slice for the stated time interval. No finite global energy is claimed for this auxiliary wave.

Now multiply the spatial metric difference by smooth cutoffs equal to one on \(|x|\le4,\ .01\le\eta\le.99\), supported in \(|x|<5,\ .005<\eta<.995\). The reference is unchanged outside. Smooth convergence with fixed cutoffs and strict energy on this compact set give the energy condition. At \(\eta=1/2\) take the real part of the physical wave and its time derivative, multiplying both data by a spatial cutoff equal to one through radius 5 and zero from radius 6. Evolve with the actual modified operator. The cutoff is applied to initial data only.

Speeds are bounded by two. In the middle time interval the backward or forward domains to the initial slice of points with \(|x|\le2\) remain inside radius 3. There the solution agrees with the auxiliary one. The inner observed cylinder lies inside this ball of agreement. In each remaining tail the maximum propagation distance is .02, less than the radial gap .05. Thus the vanishing continues through both tails on that cylinder. The full support stays inside radius 7 by the same speed bound.

At \(x_*=(r_{J_0},0,0)\), \(\eta=1/2\), the real part is \(1/A(1/2)\). A laboratory at \((.94,0,0)\) can reach this point and return with coordinate speed below \(1/2\), even between times \(1/4\) and \(3/4\). Contract the excursion along the straight segment to include an open readout neighbourhood in the laboratory envelope. The Weyl and filtered-state argument of Section~\ref{sec:quantum} now gives the bit. In particular the failure of reconstruction across this short radial distance cannot be assigned solely to a cosmological horizon.
\par\medskip\noindent\emph{Completion of the finite-dimensional assertion.}
We give the encoding since the entire support of a paired mode need not fit in the readout region. Choose a smooth compact test \(k=P(\eta_{\rm step}u)\) for the displacement, with step derivative near the middle slice. Write \(D_j=W(a_jk)\) in a pure quasifree Hadamard representation. On the slice in the small readout region choose one local canonical pair with field position \(Q_1\) shifted by \(D_j\) by \(a_j\) after rescaling. This is possible by smearing where \(u\ne0\). In a second disjoint small ball there choose a canonical pair \(Y\) commuting with the displacement. A real spatial test orthogonal to the two data of \(u\) exists by imposing two linear constraints on an infinite-dimensional test space. Use that test normalised in the slice measure for field and normal momentum. These pairs belong to the region by the local time-slice construction, using smooth compact data and a sufficiently short step.

Use a third oscillator \(Z\) in a small neighbourhood of \(|x|=7.5\) at time \(1/2\). It is spacelike to all of \(X_f\), to the two pairs and to the chosen short-step test for the displacement by the speed bound. Write \(S:\C^d\to\HH\) for the isometry placing the input in the first \(d\) Hermite levels of \(Y\), with a fixed smooth compact position wavefunction on \(Q_1\) supported in an interval \(I\) and the vacuum on \(Z\). Use fixed remaining modes as in Theorem~\ref{memory}. Let \(U_j\) be the \(d^2\) products of cyclic shifts and discrete phase rotations on \(\C^d\). Pick disjoint \(I+a_j\). Let \(V_j\) swap flag levels 0 and \(j\) for \(1\le j\le d^2\). Then
\[
 J=d^{-1}\sum_{j=1}^{d^2}V_jD_j S U_j,\qquad
 J^*TJ=d^{-2}\sum_j U_j^* S^*TS U_j=\frac{\tr(S^*TS)}d\,1_d
 \quad (T\in\A(X_f)).
\]
Indeed off-diagonal terms vanish by the orthogonal flag projections commuting with \(T\). The diagonal terms reduce by commutation, averaging over phases kills off-diagonal entries and shifts average the diagonal. Taking \(T=1\) proves isometry. The local position measurement identifies the branch without learning the input, then applying \(U_j^*\) on \(Y\) recovers it. Both conclusions tensor with a reference. Only finitely many smooth modes and displacements are used, so the Hadamard argument still applies. \end{proof}

\topic{A control in exact FLRW}
Without the metric perturbation, each of the reference histories \eqref{lcdm} and its flat counterpart is locally analytic in conformal time at regular events, as follows from the analytic Friedmann ODE and \(x>0\). Time-analytic continuation \cite{St} would forbid a test solution vanishing on the laboratory but nonzero at the accessible point. Our perturbation is smooth and spatially inhomogeneous. The observer retains the original expansion history locally. We have neither a perfectly homogeneous example nor an invisible compact object outside an ordinary enclosing sphere at small fixed scale.

\topic{Physical limits}
The reference models use idealised classical fluids. The perturbed total stress is fixed by the metric and can include shear and momentum flux. The argument does not solve the perturbed Einstein equations for dust, radiation and a cosmological constant alone. No vacuum gravitational wave is claimed. The conserved pairing does not bound physical energy near cosmological endpoints. The exact zero in a specified field region, the ability to prepare the states there, and stability under realistic noise are different questions.

\clearpage
\chap{Scope}{What the result establishes}\label{sec:end}

The experiment separates two questions. Can a traveller bring a record back? Can the laboratory deduce what that traveller would measure using only the field in its own region? In the eternal examples the first answer is yes for every event. With a finite conformal lifetime we assert this only for the specified excursions. The second can fail even with all exterior field statistics.

\begin{table}[htbp]
\centering\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.29\linewidth}p{.48\linewidth}p{.155\linewidth}@{}}
\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Result}\\
\midrule
All-time flat exterior & Two pure Hadamard states can agree there exactly and be distinguished inside with certainty. & Thm.~\ref{main}\\
Fixed outer radius & Uniformly small metric errors suffice. Uniformly small first derivatives near flat space rule out the obstruction. & Prop.~\ref{Czero}, Thm.~\ref{convex}\\
Fixed smooth smearing & At fixed nonzero response the required classical energy diverges at least quadratically in inverse metric error. & Prop.~\ref{cost}\\
Analytic time smoothing & Equality returns even with the bridge ray left in place. & Prop.~\ref{analytic}\\
Flat exterior source & Negative normal energy is required here. A specified join gives a negative complete-ray integral. & Props.~\ref{pm}, \ref{anec}\\

Paired waves & A whole oscillator is inaccessible. One can choose codes with identical low-order moments. & Thms.~\ref{pair}, \ref{memory}\\
Closed three-sphere & Strict dominant energy is possible. Two opposite classical waves solve the same engineered matter model. & Thm.~\ref{round}, Prop.~\ref{engineer}\\
Cost near the round sphere & The least sum of classical energies for a normalised hidden pair has logarithmic order in the inverse error budget. & Thm.~\ref{sharp}\\
Expanding background & An eternal model can match a finite expansion epoch. A finite conformal lifetime instead allows a time-limited metric perturbation. & Section~\ref{sec:cosmos}\\

\bottomrule
\end{tabular}
\caption{The apparatus, geometry and allowed measurements enter different assertions.}
\end{table}

\topic{What remains open}
Strict convexity of an escape function is stronger than absence of trapped null rays. The argument does not decide whether some other nontrapping metric can support a smooth all-time exterior obstruction. An isolated positive-mass exterior with physically specified matter is another question. The exact flat exterior used here has zero ADM mass.

Exact distinguishability is stated for preparations chosen in advance. A localised source switched on by a laboratory, the stability of a device over many cycles and the full energy needed to construct it are different problems. A useful next test would fix an apparatus, a perturbation class and a noise level, then measure how the best observable leakage time depends on these three choices.

\par\medskip\noindent{\small\textbf{Methodology and AI assistance.}
OpenAI's ChatGPT and Codex assisted with proof development and checking, literature searches, editing and \LaTeX{} preparation. Python (SymPy, NumPy, SciPy, mpmath) was used to check identities, sample radial and temporal solutions and evaluate the cosmological integrals. These checks do not constitute formal verification.\par}

\clearpage
\running{References}
\phantomsection

\end{document}